\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Multi-point connectivity localization for the critical four-state random-cluster model},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, four-state Potts model, fuzzy Potts model, connection probabilities, one-arm event, mixing}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryB}{Corollary B}
\newtheorem*{propositionC}{Proposition C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\lra}{\leftrightarrow}
\newcommand{\nlra}{\not\leftrightarrow}
\newcommand{\one}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\fP}{\mathfrak P}
\newcommand{\fd}{\mathfrak d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Multi-point connectivity localization for the critical\\four-state random-cluster model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(\phi\) be the critical random-cluster measure with cluster weight \(q=4\) on the square lattice \(\delta\Z^2\). Fix \(n\) points at mutual distances at least \(d\) and an even partition \(\Pi\) of them. We compare the probability that the open clusters of nearby lattice points induce exactly the partition \(\Pi\) with the probability of the corresponding event for the closed discs of radius \(\eps\) around the points: the discs of each block are connected, and no primal or dual path joins discs of different blocks. We prove that the first probability equals the product of one local factor per disc and the second probability, up to a relative error \(C\eps^c\), uniformly in \(\delta\le\eps/u_0\) and in configurations of bounded diameter. The local factor of a disc is the limiting ratio of the one-arm probabilities of its lattice point and of the disc. The same holds for dual clusters at dual vertices. This proves at \(q=4\) the estimate (3.11) of Chen and Xia in their work on the fuzzy four-state Potts model, which they state with a reference to a mixing property, in a form with one local factor per disc; for lattice points and primal patterns it is (3.11) as printed. The form with a common factor for all discs follows from a disc-centre regularity statement, which we derive from two other steps of Chen and Xia's proof; an unconditional proof of it at \(q=4\) remains open. The proof combines a one-arm ratio-mixing estimate from our earlier work with M\"obius inversion over partitions, a disc-level inclusion--exclusion that is exact when every disc is surrounded by an open circuit, and a lower bound for the exact disc events by a gluing construction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Chen and Xia \cite{cx} study the two-state fuzzy four-state Potts model on \(\delta\Z^2\), obtained by assigning independent fair signs to the open clusters of the critical random-cluster model with cluster weight \(q=4\). They prove that its even spin correlations converge, after normalization, to explicit Coulomb-gas sums \cite[Theorem~2.2]{cx}, and that its magnetization field converges in law \cite[Theorem~2.3]{cx}. In the proof of \cite[Proposition~3.1]{cx}, a spin correlation is a sum of probabilities of exact connection patterns of the points \cite[(3.5)]{cx}, and a loop observable computes the corresponding sum for small discs around the points \cite[(3.10)]{cx}. The two are linked by the estimate \cite[(3.11)]{cx}, recalled in \eqref{eq:cx311} below. It is stated in \cite[p.~6]{cx} with the sentence \emph{``The estimate (3.11) follows from the mixing property conditioned on one-arms, which can be adapted from the coupling argument in [26, Section 3]''}, where [26] is the paper of Garban, Pete and Schramm \cite{gps}, and it is not detailed there. The two-point estimate \cite[(4.7)]{cdh} of Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia is of the same kind and is stated in the same way (\emph{``We will not detail it here''}, \cite[p.~14]{cdh}), and an additive version in simply connected domains appears in the proof of \cite[Corollary~1.3]{adhlm}. In this paper we give a proof of \cite[(3.11)]{cx} at \(q=4\), in a form with one local factor per disc, and we discuss the form with a common factor.

\subsection{Setting}\label{sec:setting}

Throughout, \(q=4\) and \(p=2/3=\sqrt q/(1+\sqrt q)\). For \(\delta>0\) we write \(\phi=\phi_\delta\) for the random-cluster measure with these parameters on \(\delta\Z^2\) with nearest-neighbour edges. It is the unique infinite-volume measure, and it has no infinite cluster \cite[Theorem~2, p.~6, and Theorem~3, p.~7, with p.~10]{dst}. The dual lattice is \(\delta\Z^2+h\) with \(h:=\frac\delta2(1,1)\); each dual edge crosses exactly one primal edge, and it is \emph{dual-open} if that primal edge is closed. We write \(A\lra B\) if some vertex of \(A\) is joined to some vertex of \(B\) by a path of open edges, and \(A\lra^*B\) for the same with dual vertices and dual-open edges.

Following \cite[p.~3]{cx}, \(B_r(z):=\{z'\in\R^2:|z'-z|\le r\}\) is the \emph{closed} Euclidean disc, and \((z)_\delta\) is the point of \(\delta\Z^2\) closest to \(z\), ties being broken by a fixed order. We put
\[
 D_r(z):=\delta\Z^2\cap B_r(z),\qquad D^*_r(z):=(\delta\Z^2+h)\cap B_r(z),\qquad \Lambda_R:=\delta\Z^2\cap[-R,R]^2,
\]
and \(\Lambda_R^c:=\delta\Z^2\setminus\Lambda_R\).

\emph{Patterns} \cite[p.~5]{cx}. Let \(n\in2\N\) and \([n]:=\{1,\dots,n\}\). A pattern \(P=(P_j,p_j)_{j\le J}\) consists of a partition \((P_j)\) of \([n]\) into blocks of even size and types \(p_j\in\{0,1\}\), where type \(1\) refers to primal and type \(0\) to dual connections; \(\cP_+\) is the set of patterns whose types are all equal, and \(\cP_+=\cP_{+,1}\sqcup\cP_{+,0}\) according to the common type \cite[(3.4)]{cx}. We write the elements of \(\cP_{+,s}\) as \((\Pi,s)\), where \(\Pi\) is an \emph{even partition} of \([n]\), that is, a partition into blocks of even size. For \(x=(x_1,\dots,x_n)\in(\R^2)^n\) and \(\eps>0\), the event \(E_\eps(P)=E_\eps(P;x)\) is defined in \cite[p.~5]{cx} by: \emph{``for every \(j\), \((B_\eps(x_i))_{i\in P_j}\) are mutually \(p_j\)-connected in \(\omega\); for distinct \(j\) and \(j'\), there is no primal or dual connection in \(\omega\) between \((B_\eps(x_i))_{i\in P_j}\) and \((B_\eps(x_i))_{i\in P_{j'}}\).''} We read a primal connection between \(B_\eps(x_i)\) and \(B_\eps(x_k)\) as an open path from \(D_\eps(x_i)\) to \(D_\eps(x_k)\), and a dual connection as a dual-open path from \(D^*_\eps(x_i)\) to \(D^*_\eps(x_k)\). ``Mutually connected'' may be read pairwise, or as the existence of one cluster that meets all discs of the block; all our statements hold under both readings.

For \(\eps=0\), \cite[p.~5]{cx} defines \(E_0(P)\) \emph{``similarly, but with \(p_j\)-connections understood as among \(\{(x_i)_\delta\}_{i\in P_j}\) if \(p_j=1\) and among \(\{(x_i)_\delta+\frac\delta2(1,1)\}_{i\in P_j}\) if \(p_j=0\).''} For \(v\in(\delta\Z^2)^n\) with distinct entries and an even partition \(\Pi\), let \(\cG(\Pi;v)\) be the event that the partition of \([n]\) induced by the open clusters of \(v_1,\dots,v_n\) equals \(\Pi\), and let \(\cG^*(\Pi;v+h)\) be the same event for the dual clusters of \(v_1+h,\dots,v_n+h\). With \(v_i:=(x_i)_\delta\) we read
\[
 E_0((\Pi,1))=\cG(\Pi;v),\qquad E_0((\Pi,0))=\cG^*(\Pi;v+h):
\]
the first bullet asks that the points of each block lie in one cluster of the given type, the part of the second bullet that concerns connections of the given type excludes such connections between blocks, and its part that concerns connections of the other type between points of the given type has no content. This is the reading under which the first equality in \cite[(3.5)]{cx} holds, since the expectation of a product of independent fair signs over clusters is the probability that every cluster contains an even number of the points \cite[p.~3]{cx}. Finally, for an even partition \(\Pi\) let
\[
 \cM(\Pi;x):=\bigcap_{a\in\Pi}\ \bigcap_{i,k\in a}\{D_\eps(x_i)\lra D_\eps(x_k)\},
\]
an increasing event that contains \(E_\eps((\Pi,1);x)\) under both readings.

\emph{The local factor.} For \(s\in\R^2\) with \(|s|\le2\delta\) we put
\begin{equation}\label{eq:g}
 g_{\eps,\delta}(s):=\lim_{R\to\infty}\frac{\phi[0\lra\Lambda_R^c]}{\phi[D_\eps(s)\lra\Lambda_R^c]} .
\end{equation}
For \(\eps/\delta\) large the limit exists and lies in \((0,\infty)\) (Lemma~\ref{lem:L2}). Chen and Xia define \(g_\eps(\delta):=\phi[0\lra\infty\mid B_\eps(0)\lra\infty]\) \cite[(3.12)]{cx}. Since \(\phi\) has no infinite cluster, we read this conditional probability as the limit \eqref{eq:g} at \(s=0\), so \(g_\eps(\delta):=g_{\eps,\delta}(0)\); the same factor appears in \cite[(4.8)]{cdh}. Since \(\phi_\delta\) is the image of \(\phi_1\) under \(z\mapsto\delta z\),
\begin{equation}\label{eq:g-scaling}
 g_{\eps,\delta}(s)=g_{\eps/\delta,1}(s/\delta).
\end{equation}

\subsection{Results}\label{sec:results}

\begin{theoremA}
Let \(n\in2\N\) and \(d\in(0,1)\). There are an absolute constant \(c>0\) and constants \(C,\eps_0,u_0>0\) depending only on \((n,d)\) such that the following holds for all \(\eps\in(0,\eps_0]\), all \(\delta\in(0,\eps/u_0]\), all \(x\in(\R^2)^n\) with \(\min_{i\ne j}|x_i-x_j|\ge d\) and \(\max_{i,j}|x_i-x_j|\le2/d\), all \(v\in(\delta\Z^2)^n\) with \(|x_i-v_i|\le2\delta\) for every \(i\), and all even partitions \(\Pi\) of \([n]\).
\begin{description}
\item[(A1)] \(\displaystyle\Bigl|\phi[\cG(\Pi;v)]-\prod_{i=1}^ng_{\eps,\delta}(x_i-v_i)\,\phi[E_\eps((\Pi,1);x)]\Bigr|\le C\eps^c\,\phi[\cG(\Pi;v)]\).
\item[(A2)] If moreover \(|x_i-v_i-h|\le2\delta\) for every \(i\), then \(\phi[\cG^*(\Pi;v+h)]=\phi[\cG(\Pi;v)]\) and
\[
 \Bigl|\phi[\cG^*(\Pi;v+h)]-\prod_{i=1}^ng_{\eps,\delta}(x_i-v_i-h)\,\phi[E_\eps((\Pi,0);x)]\Bigr|\le C\eps^c\,\phi[\cG^*(\Pi;v+h)].
\]
\item[(A0)] \emph{Additive form.} There are absolute constants \(c_*,u_*>0\) and a constant \(C_n\) depending only on \(n\) such that, assuming only \(\min_{i\ne j}|x_i-x_j|\ge d\), for \(\eps/d\le c_*\), \(\delta\le\eps/u_*\), all \(v\) as above and all even \(\Pi\),
\[
 \Bigl|\phi[\cG(\Pi;v)]-\Theta\,\phi[E_\eps((\Pi,1);x)]\Bigr|\le C_n(\eps/d)^c\,\Theta\,\phi[\cM(\Pi;x)],\qquad\Theta:=\prod_{i=1}^ng_{\eps,\delta}(x_i-v_i).
\]
\end{description}
\end{theoremA}

The set of configurations in (A1) and (A2) contains
\begin{equation}\label{eq:Xnd}
 X(n,d):=\Bigl\{x\in(\R^2)^n:\ \max_i|x_i|\le\frac1d,\ \min_{i\ne j}|x_i-x_j|\ge d\Bigr\},
\end{equation}
the set on which Chen and Xia use (3.11) \cite[(3.9) and (3.14)]{cx}. For \(P\in\cP_+\), the estimate \cite[(3.11), p.~6]{cx} reads
\begin{equation}\label{eq:cx311}
 \bigl|\phi[E_0(P)]-g_\eps(\delta)^n\,\phi[E_\eps(P)]\bigr|\le C'\eps^{c'}\,\phi[E_0(P)],
\end{equation}
stated there \emph{``uniformly over \((x_1,\dots,x_n)\in(\R^2)^n\) satisfying \(\max_i|x_i|\le1/d\), for some constants \(C',c'>0\)''}.
With \(v_i:=(x_i)_\delta\) the offsets \(x_i-v_i\) lie in \(Q_\delta:=[-\frac\delta2,\frac\delta2]^2\). We measure their effect on the local factor by
\[
 \kappa(\eps/\delta):=\sup\Bigl\{\Bigl|\frac{g_{\eps,\delta}(s)}{g_{\eps,\delta}(0)}-1\Bigr|:\ s\in Q_\delta\cup(Q_\delta-h)\Bigr\},
\]
which by \eqref{eq:g-scaling} depends on \(\eps\) and \(\delta\) only through \(\eps/\delta\).

\begin{corollaryB}
Let \(n\in2\N\), \(d\in(0,1)\), and let \(c,C,\eps_0,u_0\) be as in Theorem~A. Let \(\eps\le\eps_0\) and \(\delta\le\eps/u_0\).
\begin{description}
\item[(i)] For every \(x\in X(n,d)\cap(\delta\Z^2)^n\) and every \(P\in\cP_{+,1}\), the estimate \eqref{eq:cx311} holds with \(C'\eps^{c'}=C\eps^c\).
\item[(ii)] There is \(C_n\) depending only on \(n\) such that for every \(x\in X(n,d)\) and every \(P\in\cP_+\),
\[
 \bigl|\phi[E_0(P)]-g_\eps(\delta)^n\,\phi[E_\eps(P)]\bigr|\le\bigl(C\eps^c+C_n\kappa(\eps/\delta)\bigr)\,\phi[E_0(P)].
\]
\item[(iii)] Summing (ii) over \(P\in\cP_+\), for every \(x\in X(n,d)\),
\[
 \Bigl|\sum_{P\in\cP_+}\phi[E_0(P)]-g_\eps(\delta)^n\sum_{P\in\cP_+}\phi[E_\eps(P)]\Bigr|\le\bigl(C\eps^c+C_n\kappa(\eps/\delta)\bigr)\sum_{P\in\cP_+}\phi[E_0(P)].
\]
\end{description}
\end{corollaryB}

The common factor \(g_\eps(\delta)^n\) in (ii) and (iii) costs the term \(C_n\kappa(\eps/\delta)\). It is negligible under the following statement.

\medskip
\noindent\textbf{(CR) Disc-centre regularity.} \(\kappa(u)\to0\) as \(u\to\infty\).
\medskip

\begin{propositionC}
Assume the step \cite[(A), p.~6]{cx} of Chen and Xia for \(n=2\) and \(d=\frac12\), and their \cite[Lemma~4.5, p.~10]{cx} for \(n=2\), from which they derive the first line of their step (C). Then \textup{(CR)} holds. Consequently, for every \(n\in2\N\) and \(d\in(0,1)\), Corollary~B\textup{(ii)} and \textup{(iii)} hold with an error \(C\eps^c+C_n\kappa(\eps/\delta)\) in which the second term depends only on \(\delta/\eps\) and \(n\) and tends to \(0\) as \(\delta/\eps\to0\).
\end{propositionC}

The statements of \cite{cx} used in Proposition~C are recalled in Section~\ref{sec:CR}.

\subsection{Discussion}\label{sec:discussion}

\emph{Relation to the proof of Chen and Xia.} In the proof of \cite[Proposition~3.1]{cx}, the estimate \eqref{eq:cx311} is used summed over \(P\in\cP_+\), with nonnegative terms, for \(x\in X(n,d)\) and with \(\eps=\eps(\delta)\) chosen so that \(\delta/\eps(\delta)\to0\) \cite[(3.13)--(3.14), p.~7]{cx}. Corollary~B(iii) gives this summed form with constants depending on \(n\) and \(d\), uniformly on \(X(n,d)\), up to the term \(C_n\kappa(\eps/\delta)\). Under (CR) that term depends only on \(\delta/\eps\) and tends to \(0\), which is the type of error that \cite[p.~7]{cx} absorbs: \emph{``Let \(\rho(t)\to0\) (as \(t\to0\)) dominate all occurrences of \(o_{\delta/\eps}(1)\) in the estimates above.''} For lattice points and primal patterns, Corollary~B(i) is \eqref{eq:cx311} as printed, with the uniformity set \(X(n,d)\) and closed discs. Our constants depend on \(d\) through the minimal distance between the points.

\emph{Local factors and (CR).} Theorem~A attaches to each disc the factor \(g_{\eps,\delta}(x_i-v_i)\) of the disc seen from its lattice point. For a primal pattern and points off the lattice, and for every dual pattern (whose points are the dual vertices \((x_i)_\delta+h\), while the discs \(B_\eps(x_i)\) are centred at \(x_i\)), these offsets are not zero, and replacing all factors by \(g_\eps(\delta)\) is the statement (CR). Proposition~C derives (CR) from two other steps of the proof of \cite[Proposition~3.1]{cx}, at \(n=2\); Chen and Xia derive those steps without using \eqref{eq:cx311} (Section~\ref{sec:CR}), so the argument is not circular. We do not know an unconditional proof of (CR) at \(q=4\); Remark~\ref{rem:CR-open} describes a natural route and the input it would need, a half-plane three-arm bound, which to our knowledge is stated in the literature only for \(1\le q<4\).

\emph{The two-point case.} For \(n=2\), \(\Pi=\{\{1,2\}\}\), \(v_1=x_1=0\) and \(v_2=(x_2)_\delta\), dividing (A1) by \(\phi[D_\eps(0)\lra D_\eps(x_2)]\) gives
\[
 \bigl|\phi[0\lra v_2\mid D_\eps(0)\lra D_\eps(x_2)]-g_\eps(\delta)\,g_{\eps,\delta}(x_2-v_2)\bigr|\le C\eps^c\,\phi[0\lra v_2\mid D_\eps(0)\lra D_\eps(x_2)],
\]
uniformly for \(d\le|x_2|\le2/d\). This is the relative estimate \cite[(4.7)]{cdh} with \(g_\eps(\delta)g_{\eps,\delta}(x_2-v_2)\) in place of \(g_\eps(\delta)^2\); the two agree when \(x_2\in\delta\Z^2\), and in general under (CR).

\emph{Other features.} No value of an arm exponent is used. At \(q=4\) the one-arm probability is expected to carry a logarithmic correction \cite[p.~3]{cx}; it enters only through ratios. The identity \(\phi[\cG^*(\Pi;v+h)]=\phi[\cG(\Pi;v)]\) in (A2) gives, for each even \(\Pi\) separately, the equality of the primal and dual sums used in the second equality of \cite[(3.5)]{cx}.

\subsection{Strategy}\label{sec:strategy}

The events \(\cG(\Pi;v)\) and \(E_\eps((\Pi,1);x)\) are not monotone, so mixing estimates conditioned on arm events cannot be applied to them directly. We follow the route of our earlier paper \cite[Section~3]{p1}, written there for \(1\le q<4\). First, \(\cG(\Pi;v)\) is a signed combination of the increasing events \(\cC(Q;v)\) that the points of each block of a coarser partition \(Q\) lie in one cluster (M\"obius inversion, Lemma~\ref{lem:L3}). Second, in each \(\cC(Q;v)\) the points are replaced by discs at the cost of one local factor per point (Lemma~\ref{lem:L1}). This step rests on the one-arm ratio-mixing estimate of \cite[Proposition~3.5]{p2}, proved there for \(1\le q\le4\) on bi-periodic isoradial graphs, which include the square lattice; every error term has the form ``increasing event and dual crossing of an annulus'', which the FKG inequality controls. Third, at the level of discs the same signed combination of the disc events \(\cY(Q;x)\) equals \(E_\eps((\Pi,1);x)\) exactly on the event that each disc is surrounded by an open circuit at distance between \(\eps\) and \(d/4\) from its centre (Lemma~\ref{lem:L4}); the complement costs \(O((\eps/d)^c)\) relative to \(\phi[\cM(\Pi;x)]\). This gives (A0). Fourth, (A1) follows from \(\phi[\cM(\Pi;x)]\le C(n,d)\,\phi[E_\eps((\Pi,1);x)]\), whose nontrivial half is a gluing construction: disjoint corridors join the discs of each block, and dual circuits separate the blocks (Lemmas~\ref{lem:templates} and~\ref{lem:L6}). Finally (A2) follows from (A1) by self-duality.

\subsection{Credits}\label{sec:credits}

Each technique used here is due to others, and we credit it where it is used. The estimate we prove is the step \cite[(3.11)]{cx} of Chen and Xia, and the disc events \(E_\eps(P)\), the patterns and the factor \(g_\eps(\delta)\) are theirs; the same factor and a two-point relative estimate appear in \cite[(4.7)--(4.8)]{cdh}, and an additive multi-point version in domains in the proof of \cite[Corollary~1.3]{adhlm}. Uniqueness of the infinite-volume measure, absence of infinite clusters and the box-crossing estimates at criticality for \(1\le q\le4\) are due to Duminil-Copin, Sidoravicius and Tassion \cite{dst}; the box-crossing estimates uniform in boundary conditions, the mixing estimate and the a priori one-arm bounds we use are stated and proved by Duminil-Copin and Manolescu \cite[Theorem~2.1, Propositions~2.2 and~2.9]{dm}. FKG, the spatial Markov property, the infinite-volume DLR property and self-duality are taken from Grimmett's monograph \cite{gri}. The one-arm ratio-mixing estimate \cite[Proposition~3.5]{p2} is an annular coupling in the tradition of Garban, Pete and Schramm \cite[Section~3]{gps}, to which \cite{cx} also refers, and its infinite-volume limit is an incipient infinite cluster in the sense of Kesten \cite{kesten}. The disc-centre question and the half-plane three-arm bound discussed in Section~\ref{sec:CR} refer to Duminil-Copin, Manolescu and Tassion \cite{dmt} and to Gassmann, Manolescu and Mohanarangan \cite{gmm}.

\subsection{Organization}

Section~\ref{sec:prelim} collects the inputs. Section~\ref{sec:factor} factorizes the increasing events and constructs the local factor. Section~\ref{sec:L4} proves the inversion at the level of discs. Section~\ref{sec:size} compares \(\phi[\cM(\Pi;x)]\) with \(\phi[E_\eps((\Pi,1);x)]\). Section~\ref{sec:proofA} proves Theorem~A and Corollary~B, Section~\ref{sec:CR} proves Proposition~C and discusses (CR), and Section~\ref{sec:scope} discusses the scope.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation and standard properties}\label{sec:notation}

For \(y\in\R^2\) and \(r>0\), \(\Lambda_r(y)\) denotes both the set of vertices of \(\delta\Z^2\) in \(y+[-r,r]^2\) and the subgraph they induce; \(\Lambda_r:=\Lambda_r(0)\). For a subgraph \(H\) of \(\delta\Z^2\), \(E(H)\) is its edge set and \(\partial H\) is the set of vertices of \(H\) that have a neighbour outside \(V(H)\). For a finite subgraph \(H\) and a partition \(\xi\) of \(\partial H\) (a boundary condition), \(\phi^\xi_H\) denotes the random-cluster measure on \(\{0,1\}^{E(H)}\) with parameters \((p,q)=(\frac23,4)\) in which the vertices of each block of \(\xi\) are identified when clusters are counted; \(\xi=0\) is free and \(\xi=1\) is wired. ``\(A\lra B\) in \(H\)'' means that the connecting open path uses edges of \(E(H)\) only. Distances and scales are measured in the plane in which \(\delta\Z^2\) is embedded. Constants \(c,C\in(0,\infty)\) never depend on \(\delta\), \(\eps\), the points or the configuration; their dependence on \(n\) and \(d\) is indicated, and their values may change from line to line. We write \(|z|_\infty:=\max(|z^{(1)}|,|z^{(2)}|)\) for \(z=(z^{(1)},z^{(2)})\in\R^2\).

For \(\delta\le a\le b\) let \(\pi(a,b):=\phi[\Lambda_a\lra\partial\Lambda_b\text{ in }\Lambda_b]\); by translation invariance this is also the probability of the same event around any vertex of \(\delta\Z^2\). If \(a\le a'\le b'\le b\), then \(\pi(a,b)\le\pi(a',b')\): a path from \(\Lambda_a\) to \(\partial\Lambda_b\) in \(\Lambda_b\), up to its first vertex of \(\partial\Lambda_{b'}\), is a path from \(\Lambda_{a'}\) to \(\partial\Lambda_{b'}\) in \(\Lambda_{b'}\). For \(y\in\R^2\) and \(0<a<b\) let \(V(y;a,b)\) be the event that a dual-open path joins a dual vertex of \(y+[-a,a]^2\) to a dual vertex outside \(y+[-b,b]^2\); it is decreasing, and \(V(y;a',b')\subset V(y;a,b)\) when \(a'\le a\) and \(b\le b'\).

We use the following standard properties.

\begin{description}
\item[(P1) Finite volume.] For a finite subgraph \(H\) and boundary conditions \(\xi\le\xi'\) (every block of \(\xi\) inside a block of \(\xi'\)): \(\phi^\xi_H[A\cap B]\ge\phi^\xi_H[A]\phi^\xi_H[B]\) for increasing \(A,B\) (FKG); \(\phi^{\xi'}_H[A]\ge\phi^\xi_H[A]\) for increasing \(A\) (CBC); and, for \(F\subset E(H)\), the law of the edges of \(F\) given the other edges is the random-cluster measure on the graph spanned by \(F\) with the boundary condition induced by the open paths outside \(F\) and by \(\xi\) (SMP) \cite[Section~2.1, p.~15]{dm}; see also \cite[Theorem~3.8, p.~39]{gri}.
\item[(P2) Infinite volume.] \(\phi\) is the weak limit of the free and of the wired measures on boxes \(\Lambda_N\) \cite[Theorem~4.19(a), p.~75]{gri}, the two limits being equal \cite[Theorem~3, p.~7, and p.~10]{dst}. It is positively associated \cite[Theorem~4.17(c), p.~73]{gri}, that is \(\phi[XY]\ge\phi[X]\phi[Y]\) for increasing continuous, and hence for increasing semicontinuous, \(X,Y\) \cite[(4.8)--(4.9), p.~69]{gri}. We apply this to indicators of increasing cylinder events, to their increasing limits, and, through \(\phi[(-X)(-Y)]\), to decreasing cylinder events. Since \(\phi\) has no infinite cluster, it is a DLR measure \cite[Definition~4.29, p.~78, and Theorem~4.31, p.~79]{gri}, and by the remark of \cite[p.~79]{gri} boxes may be replaced by any finite edge set \(F\): given the configuration off \(F\), the law of the edges of \(F\) is the random-cluster measure on the graph spanned by \(F\) with the boundary condition given by the partition of its vertices induced by open paths outside \(F\).
\item[(P3) Self-duality.] At the self-dual point \(p=\sqrt q/(1+\sqrt q)\) \cite[(6.9), p.~135]{gri}, \cite[Theorem~6.13, p.~137]{gri} gives \(\phi^b(A)=\bar\phi^{1-b}(A_d)\) for cylinder events \(A\), where \(\bar\phi\) is the random-cluster measure on the dual lattice and \(A_d\) the event for the dual configuration. Since \(\phi^0=\phi^1=\phi\), the configuration \(\tau\omega^*\) on \(\delta\Z^2\) in which an edge \(e\) is open if and only if the dual edge \(e+h\) is dual-open in \(\omega\) has law \(\phi\).
\item[(P4) Planar duality.] (a) A primal edge and a dual edge intersect only if they cross each other, and then they are not both open; so an open path and a dual-open path are disjoint as curves. (b) Let \(y\in\R^2\), \(a\ge2\delta\), \(b\ge8a\), and let \(F\) be a set of edges containing every edge with an endpoint outside \(\Lambda_a(y)\). If the graph \((\delta\Z^2,\text{open edges of }F)\) has two distinct clusters each containing a vertex of \(\Lambda_a(y)\) and a vertex outside \(\Lambda_b(y)\), then \(V(y;2a,b/2)\) occurs. Indeed, each of the two clusters contains an open path that crosses the region between the squares \(y+[-a-\delta,a+\delta]^2\) and \(y+[-b,b]^2\); every open edge in this region belongs to \(F\), so the two crossings are not joined by open edges of the region, and planar duality gives a dual-open crossing of the region.
\end{description}

\subsection{Box crossings}\label{sec:rsw}

For an axis-parallel rectangle \(R\), an open crossing of \(R\) between two opposite sides is an open path whose intersection with \(R\) contains a curve joining these sides; dual crossings are defined in the same way. The long-way crossing joins the two shorter sides.

\begin{theorem}[{\cite[Theorem~2.1, p.~16]{dm}}]\label{thm:rsw}
\emph{``For \(\rho,\eps>0\), there exist \(c'>0\) and \(c=c(\rho,\eps)>0\) such that for every \(p\), every \(1\le n\le L(p)\), every graph \(G\) containing \([-\eps n,(\rho+\eps)n]\times[-\eps n,(1+\eps)n]\) and every boundary conditions \(\xi\), \(c\le\phi^\xi_{G,p}[\mathcal C([0,\rho n]\times[0,n])]\le1-c\). (RSW) Moreover, if \(A_n\) denotes the event that there exists an open circuit surrounding \(\Lambda_n\) in \(\mathrm{Ann}(n,2n)\), \(\phi^0_{\mathrm{Ann}(2n,n),p}[A_n]\ge c'>0\). (RSW\('\))''}
\end{theorem}

Here \(1\le q\le4\) is fixed \cite[p.~5]{dm}, \(\mathcal C(R)\) is the event of an open crossing of \(R\) between its left and right sides, \(\mathrm{Ann}(n,2n)\) is the annulus \(\Lambda_{2n}\setminus\Lambda_{n-1}\) in lattice units (the subscript \(\mathrm{Ann}(2n,n)\) is printed so), and \(L(p_c)=\infty\) \cite[p.~6]{dm}. The \(\eps\) of Theorem~\ref{thm:rsw} is not ours; we use it with \(\eps=1\), so that \(G\) must contain the rectangle enlarged by its shorter side on every side. By (P1) and (P2), the bounds hold under \(\phi\) and under every conditional law of \(\phi\) given the edges outside such an enlarged rectangle. Moving the sides of a rectangle by at most \(\delta\) changes the constants only, since all rectangles below have sides at least \(50\delta\). By monotonicity in the length, the constant in (RSW) is uniform over aspect ratios \(\rho\) in a bounded interval. We use the following consequences, for \(y\in\delta\Z^2\).

\emph{Circuits.} For \(r\ge2\delta\) let \(\mathrm{Circ}(y;r)\) be the event that an open circuit surrounds \(\Lambda_r(y)\) and uses only edges with both endpoints in \(\Lambda_{3r}(y)\setminus\Lambda_r(y)\). There is \(c_{\rm RSW}>0\) such that, for every finite \(H\) containing \(\Lambda_{3r}(y)\), every boundary condition and every configuration of the other edges of \(H\),
\begin{equation}\label{eq:circ}
 \phi^\xi_H[\mathrm{Circ}(y;r)\mid\text{edges of }H\text{ outside }\Lambda_{3r}(y)\setminus\Lambda_r(y)]\ge c_{\rm RSW},
\end{equation}
and the same holds under \(\phi\). Indeed, choose an integer \(m\) with \(r/\delta<m\le3r/(2\delta)\); the annulus \(\mathrm{Ann}(m,2m)\) scaled by \(\delta\) lies in \(\Lambda_{3r}(y)\setminus\Lambda_r(y)\), the conditional law dominates the free measure on it by (P1), and (RSW\('\)) applies. The vertices of such a circuit lie outside the square \(y+[-r,r]^2\), so its edges do not meet this square and the circuit, a Jordan curve, encloses it.

\emph{Dual crossings of annuli.} If \(2\delta\le a\) and \(3a\le b\), then
\begin{equation}\label{eq:V}
 \phi[V(y;a,b)]\le C_V(a/b)^{c_V}.
\end{equation}
Indeed, the edge sets of the annuli \(\Lambda_{3^{j+1}a}(y)\setminus\Lambda_{3^ja}(y)\), \(0\le j<J:=\lfloor\log_3(b/a)\rfloor\), are disjoint, and these annuli lie in \(y+[-b,b]^2\); an open circuit in any of them that surrounds \(\Lambda_{3^ja}(y)\) separates \(y+[-a,a]^2\) from the complement of \(y+[-b,b]^2\), so by (P4a) it blocks every dual-open path counted by \(V\); and \eqref{eq:circ} with successive conditioning gives \(\phi[V]\le(1-c_{\rm RSW})^J\).

\emph{Gluing of arms.} For \(2\delta\le a\le b\) and \(c_1\ge3b\),
\begin{equation}\label{eq:glue}
 \pi(a,c_1)\ge c_{\rm RSW}\,\pi(a,3b)\,\pi(b,c_1).
\end{equation}
Indeed, a path from \(\Lambda_a\) to \(\partial\Lambda_{3b}\) in \(\Lambda_{3b}\) and a path from \(\Lambda_b\) to \(\partial\Lambda_{c_1}\) in \(\Lambda_{c_1}\) both meet every circuit realizing \(\mathrm{Circ}(0;b)\) (each starts inside it and ends at a vertex that lies on it or outside it), so the three increasing events together imply \(\Lambda_a\lra\partial\Lambda_{c_1}\) in \(\Lambda_{c_1}\); apply (P2) and \eqref{eq:circ}.

\emph{Bounded ratios.} For every \(\lambda\ge1\) there is \(c(\lambda)>0\) with \(\pi(a,\lambda a)\ge c(\lambda)\) for \(a\ge\delta\); this is the lower bound in \cite[Proposition~2.2, (2.4), p.~17]{dm}, \emph{``\((r/R)^{1/2-c}\lesssim\pi_1(p,r,R)\)''}, stated for \(1\le q\le4\) and \(1\le r\le R\le L(p)\).

\emph{Dual crossings of rectangles.} For every \(\lambda\ge1\) there is \(c(\lambda)>0\) such that every axis-parallel rectangle with sides \(\ell\ge w\ge50\delta\) and \(\ell\le\lambda w\) has a dual-open long-way crossing with \(\phi\)-probability at least \(c(\lambda)\). Indeed, if there is none, then by planar duality the rectangle enlarged by \(\delta\) has an open crossing between its long sides, whose probability is at most \(1-c\) by (RSW).

\subsection{Mixing}\label{sec:mix}

\begin{proposition}[{\cite[Proposition~2.9, p.~19]{dm}}]\label{prop:mix}
\emph{``There exists \(c_{\rm mix}>0\) such that for every \(p\in(0,1)\) and every \(r\le R\) with \(R/r\) large enough, every \(G\supset\Lambda_R\) and every event \(A\) depending on edges in \(\Lambda_r\), we have that for every two boundary conditions \(\xi\) and \(\psi\), \(|\phi^\psi_{G,p}[A]-\phi^\xi_{G,p}[A]|\le(r/R)^{c_{\rm mix}}\phi^\psi_{G,p}[A]\).''}
\end{proposition}

Fix \(K_0\ge2\) so large that \(R/r\ge K_0\) suffices in Proposition~\ref{prop:mix} and \(K_0^{-c_{\rm mix}}\le\frac12\). Then \(\frac12\phi^\psi_G[A]\le\phi^\xi_G[A]\le\frac32\phi^\psi_G[A]\) for all \(\xi,\psi\). By (P2), \(\phi[A]\) is an average of \(\phi^\psi_G[A]\) over boundary conditions \(\psi\) induced by the outside, so for \(y\in\delta\Z^2\), \(r\ge\delta\), every finite \(G\supset\Lambda_{K_0r}(y)\), every event \(A\) depending on the edges of \(\Lambda_r(y)\) and every \(\xi\),
\begin{equation}\label{eq:mix2}
 \tfrac12\,\phi[A]\le\phi^\xi_G[A]\le2\,\phi[A].
\end{equation}

\subsection{One-arm ratio mixing}\label{sec:ratio}

We use the one-arm ratio-mixing estimate of our earlier paper \cite{p2}, proved there for \(1\le q\le4\) on every bi-periodic isoradial graph \(G\), in the normalization in which every face is inscribed in a circle of radius one \cite[Section~3, p.~8]{p2}. The square lattice \(\sqrt2\,\Z^2\) is such a graph, and its critical edge parameter at \(q=4\) is \(2/3\) \cite[(1.1) and the sentence after it, p.~2]{p2}. The map \(z\mapsto\delta z/\sqrt2\) carries it onto \(\delta\Z^2\) and multiplies all scales by \(\delta/\sqrt2\). We restate the definition and the result after this scaling; the conditions \(u\ge u_0\) and \(v-2\ge Ku\) of \cite{p2} become \(a\ge u_0\delta/\sqrt2\) and \(b-\sqrt2\delta\ge Ka\); we require the stronger condition \(a\ge u_R\delta\) with \(u_R:=\max(u_0/\sqrt2,8)\).

\begin{definition}[{Primal data, \cite[Definition~3.4, p.~10]{p2}}]\label{def:data}
Let \(y\in\R^2\) and \(b>0\). A primal datum at scale \(b\) around \(y\) is \(\fd=(H,\xi,T,\omega_{\rm out})\), where \(H\) is a finite subgraph of \(\delta\Z^2\) with \(V(H)\supset\Lambda_b(y)\), \(\xi\) is a boundary condition on \(\partial H\), \(T\subset V(H)\setminus\Lambda_b(y)\) is non-empty, and \(\omega_{\rm out}\) is a configuration of \(E(H)\setminus E(\Lambda_b(y))\). For non-empty \(B\subset\Lambda_b(y)\) with \(\phi^\xi_H[B\lra T\mid\omega_{\rm out}]>0\), \(P_\fd\) is the law \(\phi^\xi_H[\,\cdot\mid\omega_{\rm out},\,B\lra T]\) restricted to \(E(\Lambda_b(y))\), connections using the identifications of \(\xi\). By (P1), for \(a<b\) the restriction of \(P_\fd\) to \(E(\Lambda_a(y))\) is a mixture of the laws \(P_{\fd'}\) over the data \(\fd'=(H,\xi,T,\omega_{\rm out}\cup\kappa)\) at scale \(a\), \(\kappa\) ranging over configurations of \(E(\Lambda_b(y))\setminus E(\Lambda_a(y))\).
\end{definition}

\begin{proposition}[{\cite[Proposition~3.5, p.~10]{p2}, for \(G=\sqrt2\,\Z^2\)}]\label{prop:R}
There are \(K\ge8\), \(u_R\ge8\) and \(C_R,c_R>0\) such that the following holds for every \(y\in\R^2\), \(a\ge u_R\delta\), non-empty \(B\subset\Lambda_a(y)\) and \(X\colon\{0,1\}^{E(\Lambda_a(y))}\to[0,\infty)\).
\begin{enumerate}
\item[(i)] As \(b\to\infty\), \(P_\fd\) converges, uniformly over primal data \(\fd\) at scale \(b\) around \(y\), to a law \(P^B_{\infty,y}\) on cylinder events, and \(|P_\fd[X]-P^B_{\infty,y}[X]|\le C_R(a/b)^{c_R}P^B_{\infty,y}[X]\) for \(\fd\) at scale \(b\ge Ka\).
\item[(ii)] Let \(b-\sqrt2\delta\ge Ka\) and let \(\omega_{\rm out}\) be the configuration of the edges outside \(E(\Lambda_b(y))\). Let \(T=T(\omega_{\rm out})\) be a measurable union of clusters of the graph \((\delta\Z^2,\text{open edges of }\omega_{\rm out})\), contained in \(\delta\Z^2\setminus\Lambda_{b-\sqrt2\delta}(y)\), or a fixed set of vertices outside \(\Lambda_b(y)\). Then \(\phi[X\one\{B\lra T\}]=(1+\eta)P^B_{\infty,y}[X]\,\phi[B\lra T]\) with \(|\eta|\le C_R(a/b)^{c_R}\).
\item[(iii)] For \(a'\ge a\), \(P^B_{\infty,y}\) gives positive probability to the event that all edges of \(E(\Lambda_{a'}(y))\) are open.
\end{enumerate}
\end{proposition}

For \(y\in\delta\Z^2\), translation by \(y\) maps data around \(0\) to data around \(y\), so \(P^B_{\infty,y}[X]=P^{B-y}_{\infty,0}[X(\cdot+y)]\). The proof of (ii) in \cite{p2} conditions on \(\omega_{\rm out}\); we need the resulting form with a weight, and repeat the argument.

\begin{lemma}\label{lem:R-weight}
Let \(y\), \(a\), \(B\), \(X\), \(b\) and \(T\) be as in Proposition~\ref{prop:R}(ii), with \(T\) a measurable union of clusters of \(\omega_{\rm out}\) contained in \(\delta\Z^2\setminus\Lambda_{b-\sqrt2\delta}(y)\), and let \(W=W(\omega_{\rm out})\ge0\) be bounded and measurable. Then
\[
 \phi\bigl[X\one\{B\lra T\}W\bigr]=(1+\eta)\,P^B_{\infty,y}[X]\,\phi\bigl[\one\{B\lra T\}W\bigr],\qquad|\eta|\le2C_R(a/b)^{c_R}.
\]
\end{lemma}

\begin{proof}
Fix \(\omega_{\rm out}\). By (P2), the law of the edges of \(\Lambda_b(y)\) is \(\phi^\zeta_{\Lambda_b(y)}\), where \(\zeta\) is the partition of \(\partial\Lambda_b(y)\) induced by the clusters of \(\omega_{\rm out}\). After its last vertex in \(\Lambda_b(y)\), a path from \(B\) to \(T\) uses only edges of \(\omega_{\rm out}\), so that vertex lies in \(T\), a union of clusters of \(\omega_{\rm out}\). Hence, given \(\omega_{\rm out}\), \(\{B\lra T\}\) is the event that \(B\) is joined to \(T_\partial:=T\cap\Lambda_b(y)\) in \((\Lambda_b(y),\zeta)\), and \(T_\partial\subset\Lambda_b(y)\setminus\Lambda_{b'}(y)\) with \(b':=b-\sqrt2\delta\). If this event has conditional probability zero, both sides vanish for this \(\omega_{\rm out}\). Otherwise, by Definition~\ref{def:data} the conditional law of the edges of \(\Lambda_{b'}(y)\) given \(\omega_{\rm out}\) and \(B\lra T\) is a mixture of laws \(P_\fd\) over primal data \(\fd=(\Lambda_b(y),\zeta,T_\partial,\kappa)\) at scale \(b'\ge Ka\). By Proposition~\ref{prop:R}(i), each \(P_\fd[X]\), hence their mixture, is \((1+\eta(\omega_{\rm out}))P^B_{\infty,y}[X]\) with \(|\eta(\omega_{\rm out})|\le C_R(a/b')^{c_R}\le2C_R(a/b)^{c_R}\) (we take \(c_R\le1\), as we may). Multiply by \(\phi[B\lra T\mid\omega_{\rm out}]\,W(\omega_{\rm out})\) and integrate.
\end{proof}

\section{Factorization of increasing events}\label{sec:factor}

Let \(\fP_n\) be the set of partitions of \([n]\), ordered by refinement: \(Q\ge\Pi\) if every block of \(\Pi\) lies in a block of \(Q\). Let \(\fP_n^*\subset\fP_n\) consist of the partitions without singletons; if \(\Pi\in\fP^*_n\) and \(Q\ge\Pi\), then \(Q\in\fP^*_n\). For \(v\in(\delta\Z^2)^n\), sets \(D=(D_1,\dots,D_n)\) of vertices and \(Q\in\fP^*_n\) put
\begin{align*}
 \cC(Q;v)&:=\bigcap_{a\in Q}\{\text{all }v_i,\ i\in a,\text{ lie in one open cluster}\},\\
 \cY(Q;D)&:=\bigcap_{a\in Q}\{\text{some open cluster meets }D_i\text{ for every }i\in a\}.
\end{align*}
Both are increasing. For \(x\in(\R^2)^n\) we write \(\cY(Q;x):=\cY(Q;(D_\eps(x_i))_i)\).

The following lemma is \cite[Lemma~3.2, p.~7]{p1}, proved there on \(\Z^2\) for \(1\le q<4\) with discs centred at the marked points. We give the proof at \(q=4\) for arbitrary sets \(D_k\ni v_k\); it uses Proposition~\ref{prop:R} and Lemma~\ref{lem:R-weight} in place of the corresponding statement of \cite{p1}.

\begin{lemma}[Factorization]\label{lem:L1}
There are absolute constants \(K_2\ge32\), \(c_1>0\) and, for each \(n\ge2\), a constant \(C_n\) such that the following holds. Let \(d_0>0\) and \(\rho\ge u_R\delta\) with \((\rho/d_0)^{1/3}\le1/K_2\). Let \(v_1,\dots,v_n\in\delta\Z^2\) with \(|v_i-v_k|\ge4d_0\) for \(i\ne k\), and let \(D_k\subset\Lambda_\rho(v_k)\) be sets with \(v_k\in D_k\). Put \(\rho':=\rho^{2/3}d_0^{1/3}\) and
\[
 \theta_k:=P^{D_k-v_k}_{\infty,0}\bigl[0\lra\partial\Lambda_{\rho'}\text{ in }\Lambda_{\rho'}\bigr].
\]
Then for every \(Q\in\fP^*_n\),
\[
 \phi[\cC(Q;v)]=(1+\eta_Q)\prod_{k=1}^n\theta_k\ \phi[\cY(Q;D)],\qquad|\eta_Q|\le C_n(\rho/d_0)^{c_1}.
\]
\end{lemma}

\begin{proof}
Write \(t:=(\rho/d_0)^{1/3}\) and \(d_1:=\rho^{1/3}d_0^{2/3}\), so that \(\rho/\rho'=\rho'/d_1=d_1/d_0=t\). For \(j\in\{0,\dots,n\}\) and a block \(b\) of \(Q\), the \emph{stage-\(j\) requirements} of \(b\) are ``contains \(v_i\)'' for \(i\in b\) with \(i\le j\), and ``meets \(D_i\)'' for \(i\in b\) with \(i>j\). Let
\[
 H_j:=\bigcap_{b\in Q}\{\text{some open cluster satisfies all stage-\(j\) requirements of }b\}.
\]
Then \(H_0=\cY(Q;D)\), \(H_n=\cC(Q;v)\), and each \(H_j\) is increasing. Fix \(k\in[n]\), put \(x:=v_k\), and let \(a\) be the block of \(Q\) that contains \(k\). We show that
\begin{equation}\label{eq:L1-step}
 \phi[H_k]=(1+\eta_k)\,\theta_k\,\phi[H_{k-1}],\qquad|\eta_k|\le C_0t^{c_2},
\end{equation}
with absolute \(C_0,c_2\). Since \(1+\eta_k\ge0\), the product of these factors over \(k\) differs from \(1\) by at most \(2nC_0t^{c_2}\) when \(nC_0t^{c_2}\le1\), and by at most \((1+C_0)^n\le(1+C_0)^nnC_0t^{c_2}\) otherwise; this gives the lemma with \(c_1:=c_2/3\).

The requirements at indices \(i\ne k\) are called \emph{far}. Every set named in them lies outside \(\Lambda_{2d_0}(x)\), because \(D_i\subset\Lambda_\rho(v_i)\), \(|v_i-x|_\infty\ge4d_0/\sqrt2\) and \(\rho\le d_0/512\). Let \(\omega_{\rm out}\) be the configuration of the edges outside \(E(\Lambda_{d_1}(x))\), and call the clusters of \((\delta\Z^2,\text{open edges of }\omega_{\rm out})\) the \(\omega_{\rm out}\)-clusters. All edges at a vertex of \(\Lambda_{d_1-\delta}(x)\) lie in \(E(\Lambda_{d_1}(x))\), so such a vertex is an isolated \(\omega_{\rm out}\)-cluster. Define
\begin{itemize}
\item \(W:=\one\{\)for every block \(b\ne a\), some \(\omega_{\rm out}\)-cluster satisfies all requirements of \(b\}\); the requirements of \(b\ne a\) are the same at stages \(k-1\) and \(k\);
\item \(T_a:=\) the union of the \(\omega_{\rm out}\)-clusters that satisfy all far requirements of \(a\). Since \(|a|\ge2\), the block \(a\) has a far requirement, which no vertex of \(\Lambda_{d_1-\delta}(x)\) satisfies, so \(T_a\subset\delta\Z^2\setminus\Lambda_{d_1-\delta}(x)\);
\item \(\widetilde H_{k-1}:=\{W=1\}\cap\{D_k\lra T_a\}\) and \(\widetilde H_k:=\{W=1\}\cap\{x\lra T_a\}\).
\end{itemize}
Opening edges merges \(\omega_{\rm out}\)-clusters, and a cluster that contains one satisfying some requirements satisfies them too. So \(W\) is increasing, \(T_a\) grows, and \(\widetilde H_{k-1}\), \(\widetilde H_k\) are increasing. Also \(\widetilde H_j\subset H_j\) for \(j\in\{k-1,k\}\): for \(b\ne a\), the open cluster of the \(\omega_{\rm out}\)-cluster counted by \(W\) satisfies the requirements of \(b\), and for \(a\), the open cluster of a vertex of \(T_a\) satisfies the far requirements of \(a\) and meets \(D_k\) (respectively contains \(x\)).

\emph{Step 1: \(\phi[H_j\setminus\widetilde H_j]\le C t^{c_V}\phi[H_j]\) for \(j\in\{k-1,k\}\).} On \(H_j\) choose for every block \(b\) an open cluster \(C_b\) satisfying its stage-\(j\) requirements, and for every far requirement of \(b\) a vertex of \(C_b\) realizing it (the point \(v_i\), or a vertex of \(C_b\cap D_i\)). If for every \(b\ne a\) the chosen vertices of \(b\) lie in one \(\omega_{\rm out}\)-cluster, then \(W=1\). If the chosen vertices of \(a\) lie in one \(\omega_{\rm out}\)-cluster \(K\), then \(K\subset T_a\) and \(K\subset C_a\), so \(C_a\) joins \(D_k\) (respectively \(x\)) to \(T_a\). Hence on \(H_j\setminus\widetilde H_j\) some block has two chosen vertices in distinct \(\omega_{\rm out}\)-clusters \(K_1\ne K_2\), both contained in one open cluster. An open path from \(K_1\) to \(K_2\) uses an edge of \(E(\Lambda_{d_1}(x))\); its part before the first such edge, and the reversed part after the last one, show that \(K_1\) and \(K_2\) each contain a vertex of \(\Lambda_{d_1}(x)\), and each contains its chosen vertex, which lies outside \(\Lambda_{2d_0}(x)\). By (P4b), applied with \(F\) the edges outside \(E(\Lambda_{d_1}(x))\), the event \(V(x;2d_1,d_0)\) occurs. It is decreasing and \(H_j\) is increasing, so (P2) and \eqref{eq:V} give \(\phi[H_j\setminus\widetilde H_j]\le\phi[H_j]\phi[V(x;2d_1,d_0)]\le Ct^{c_V}\phi[H_j]\). (Here and below, (P2) is applied to an increasing event through the cylinder events in which the required paths lie in \(\Lambda_L\), which increase to it as \(L\to\infty\).)

\emph{Step 2.} Let \(X_x:=\{x\lra\partial\Lambda_{\rho'}(x)\text{ in }\Lambda_{\rho'}(x)\}\). A path from \(x\) to \(T_a\) leaves \(\Lambda_{\rho'}(x)\), and \(x\in D_k\), so \(\widetilde H_k\subset X_x\cap\widetilde H_{k-1}\). On \((X_x\cap\widetilde H_{k-1})\setminus\widetilde H_k\), the cluster of \(x\) reaches \(\partial\Lambda_{\rho'}(x)\), which lies outside \(\Lambda_{\rho'/2}(x)\), and a different open cluster joins \(D_k\subset\Lambda_\rho(x)\) to \(T_a\), outside \(\Lambda_{\rho'}(x)\). The parts of these paths after their last vertices in \(\Lambda_\rho(x)\) lie in distinct clusters of the open edges outside \(E(\Lambda_\rho(x))\), so by (P4b) the event \(V(x;2\rho,\rho'/4)\) occurs. As in Step~1, using \(\rho/\rho'=t\le1/32\) (the bound needs \(t\le1/24\)),
\[
 \phi[\widetilde H_k]\ \ge\ \bigl(1-Ct^{c_V}\bigr)\,\phi[X_x\cap\widetilde H_{k-1}],\qquad\phi[\widetilde H_k]\le\phi[X_x\cap\widetilde H_{k-1}].
\]

\emph{Step 3.} We apply Lemma~\ref{lem:R-weight} with centre \(x\), \(a:=\rho'\ge u_R\delta\), \(B:=D_k\subset\Lambda_{\rho'}(x)\), \(X:=\one_{X_x}\), \(b:=d_1\), target \(T_a\) and weight \(W\). Its hypotheses hold: \(T_a\) and \(W\) are measurable functions of \(\omega_{\rm out}\), \(T_a\) is a union of \(\omega_{\rm out}\)-clusters avoiding \(\Lambda_{d_1-\sqrt2\delta}(x)\subset\Lambda_{d_1-\delta}(x)\), and \(d_1-\sqrt2\delta\ge d_1/2\ge K\rho'\) because \(\rho'/d_1=t\le1/(2K)\) for \(K_2\ge2K\). Since \(P^{D_k}_{\infty,x}[X_x]=\theta_k\) by translation invariance,
\[
 \phi[X_x\cap\widetilde H_{k-1}]=\bigl(1+O(t^{c_R})\bigr)\,\theta_k\,\phi[\widetilde H_{k-1}].
\]

Combining Step~1 for \(j=k\) and \(j=k-1\) with Steps~2 and~3, and choosing \(K_2\) so large that \(Ct^{c_V}\le\frac12\), we obtain \eqref{eq:L1-step} with \(c_2:=\min(c_V,c_R)\).
\end{proof}

\begin{lemma}[Local factor]\label{lem:L2}
There are absolute constants \(u_1\ge u_R\) and \(C,c_1,c_\flat,C_\flat>0\) such that the following holds for \(\eps\ge u_1\delta\) and \(s\in\R^2\) with \(|s|\le2\delta\). Put \(\rho:=\eps+2\delta\).
\begin{enumerate}
\item[(a)] The limit \(g_{\eps,\delta}(s)\) in \eqref{eq:g} exists and lies in \((0,\infty)\).
\item[(b)] For \(d_0>0\) with \((\rho/d_0)^{1/3}\le1/K_2\), put \(\rho':=\rho^{2/3}d_0^{1/3}\) and \(\theta(d_0;s):=P^{D_\eps(s)}_{\infty,0}[0\lra\partial\Lambda_{\rho'}\text{ in }\Lambda_{\rho'}]\). Then \(|\theta(d_0;s)/g_{\eps,\delta}(s)-1|\le C(\rho/d_0)^{c_1}\).
\item[(c)] \(c_\flat\le g_{\eps,\delta}(s)/g_{\eps,\delta}(0)\le C_\flat\).
\end{enumerate}
\end{lemma}

\begin{proof}
Since \(|s|\le2\delta\le\eps\), we have \(0\in D_\eps(s)\subset\Lambda_\rho\). Let \(d_0\) be as in (b), \(t:=(\rho/d_0)^{1/3}\), \(d_1:=\rho^{1/3}d_0^{2/3}\), \(X_0:=\{0\lra\partial\Lambda_{\rho'}\text{ in }\Lambda_{\rho'}\}\), and let \(R\ge d_0\). The target \(T:=\Lambda_R^c\) is a fixed set of vertices outside \(\Lambda_{d_1}\). A path from \(0\) to \(T\) leaves \(\Lambda_{\rho'}\), so \(\{0\lra T\}\subset X_0\cap\{D_\eps(s)\lra T\}\), and on the difference the cluster of \(0\) and a different cluster joining \(D_\eps(s)\) to \(T\) produce \(V(0;2\rho,\rho'/4)\) by (P4b). As in Step~2 of the proof of Lemma~\ref{lem:L1}, \(\phi[0\lra T]=(1+O(t^{c_V}))\phi[X_0\cap\{D_\eps(s)\lra T\}]\), and Proposition~\ref{prop:R}(ii) with \(a:=\rho'\), \(b:=d_1\), \(B:=D_\eps(s)\), \(X:=\one_{X_0}\) gives \(\phi[X_0\cap\{D_\eps(s)\lra T\}]=(1+O(t^{c_R}))\theta(d_0;s)\phi[D_\eps(s)\lra T]\). Hence, for every admissible \(d_0\) and every \(R\ge d_0\),
\begin{equation}\label{eq:L2-star}
 \frac{\phi[0\lra\Lambda_R^c]}{\phi[D_\eps(s)\lra\Lambda_R^c]}=\bigl(1+O(t^{c_2})\bigr)\,\theta(d_0;s).
\end{equation}
The law \(P^{D_\eps(s)}_{\infty,0}\) does not depend on \(d_0\), and the event \(\{0\lra\partial\Lambda_r\text{ in }\Lambda_r\}\) decreases in \(r\); so \(\theta(d_0;s)\) is non-increasing in \(d_0\) and has a limit \(g\ge0\) as \(d_0\to\infty\). Taking \(d_0=R\) in \eqref{eq:L2-star} and letting \(R\to\infty\) shows that the ratio converges to \(g\); letting \(R\to\infty\) in \eqref{eq:L2-star} at fixed \(d_0\) gives \(g=(1+O(t^{c_2}))\theta(d_0;s)\), which is (b) after renaming \(c_2/3\) as \(c_1\). By Proposition~\ref{prop:R}(iii), \(\theta(d_0;s)>0\): under \(P^{D_\eps(s)}_{\infty,0}\) all edges of \(\Lambda_{\rho'}\) are open with positive probability, and then \(X_0\) holds. So \(g>0\), proving (a).

For (c), \(D_{\eps-2\delta}(0)\subset D_\eps(s)\subset D_{\eps+2\delta}(0)\), and \(\Lambda_{\eps/2}\subset D_{\eps-2\delta}(0)\), \(D_{\eps+2\delta}(0)\subset\Lambda_{2\eps}\) for \(\eps\ge8\delta\). Hence, for every \(s\) with \(|s|\le2\delta\), including \(s=0\),
\[
 \phi[\Lambda_{\eps/2}\lra\Lambda_R^c]\le\phi[D_\eps(s)\lra\Lambda_R^c]\le\phi[\Lambda_{2\eps}\lra\Lambda_R^c].
\]
The ratio \(g_{\eps,\delta}(s)/g_{\eps,\delta}(0)\) is the limit of \(\phi[D_\eps(0)\lra\Lambda_R^c]/\phi[D_\eps(s)\lra\Lambda_R^c]\), so it suffices that \(\phi[\Lambda_{\eps/2}\lra\Lambda_R^c]\ge c\,\phi[\Lambda_{2\eps}\lra\Lambda_R^c]\) for large \(R\). This follows as in \eqref{eq:glue}: a path from \(\Lambda_{\eps/2}\) to \(\partial\Lambda_{6\eps}\) in \(\Lambda_{6\eps}\), the event \(\mathrm{Circ}(0;2\eps)\) and a path from \(\Lambda_{2\eps}\) to \(\Lambda_R^c\) are increasing, their intersection implies \(\Lambda_{\eps/2}\lra\Lambda_R^c\), and the first two have probabilities at least \(c(12)\) and \(c_{\rm RSW}\).
\end{proof}

\begin{lemma}[Inversion at the level of points]\label{lem:L3}
Let \(\zeta(\Pi,Q):=\one\{\Pi\le Q\}\) on \(\fP_n\) and let \(\mu:=\zeta^{-1}\), which exists because \(\zeta\) is unitriangular with respect to any linear extension of \(\le\). Then \(\mu(\Pi,Q)=0\) unless \(\Pi\le Q\), and \(\sum_{Q:\,\Pi\le Q\le\sigma}\mu(\Pi,Q)=\one\{\Pi=\sigma\}\) for \(\Pi\le\sigma\). For \(v\in(\delta\Z^2)^n\) with distinct entries and \(\Pi\in\fP^*_n\),
\[
 \one_{\cG(\Pi;v)}=\sum_{Q\ge\Pi}\mu(\Pi,Q)\,\one_{\cC(Q;v)}\qquad\text{pointwise.}
\]
\end{lemma}

\begin{proof}
The first two claims are the identities \(\mu\zeta=\mathrm{id}\) and the triangularity of \(\zeta^{-1}\). Let \(\pi_\omega\) be the partition of \([n]\) induced by the open clusters of the \(v_i\). Then \(\cC(Q;v)=\{\pi_\omega\ge Q\}\) and \(\cG(\Pi;v)=\{\pi_\omega=\Pi\}\), so \(\one_{\cC(Q;v)}=\sum_{\Pi'\ge Q}\one_{\cG(\Pi';v)}\) for every \(Q\); applying \(\mu\) inverts this triangular system.
\end{proof}

\section{Inversion at the level of discs}\label{sec:L4}

\begin{lemma}\label{lem:L4}
Let \(\min_{i\ne k}|x_i-x_k|\ge d\), \(16\eps\le d\), \(\eps\ge2\delta\), and \(v_i\in\delta\Z^2\) with \(|x_i-v_i|\le2\delta\). For each \(i\) let \(O_i\) be the event that some open circuit of \(\delta\Z^2\) lies in the open annulus \(\{z:\eps<|z-x_i|<d/4\}\) and surrounds \(x_i\), and let \(O:=\bigcap_iO_i\). For every \(\Pi\in\fP^*_n\) and under either reading of \(E_\eps\):
\begin{enumerate}
\item[(a)] on \(O\), \(\sum_{Q\ge\Pi}\mu(\Pi,Q)\one_{\cY(Q;x)}=\one_{E_\eps((\Pi,1);x)}\);
\item[(b)] \(\bigl|\sum_{Q\ge\Pi}\mu(\Pi,Q)\phi[\cY(Q;x)]-\phi[E_\eps((\Pi,1);x)]\bigr|\le C_n(\eps/d)^{c_3}\,\phi[\cM(\Pi;x)]\), with an absolute \(c_3>0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Write \(D_i:=D_\eps(x_i)\) and \(D^*_i:=D^*_\eps(x_i)\). On \(O\) fix, for each \(i\), an open circuit \(\Gamma_i\) as in \(O_i\). Its bounded complementary component contains the closed disc \(B_\eps(x_i)\), which is connected, disjoint from \(\Gamma_i\) and contains \(x_i\). Every point of \(B_\eps(x_k)\), \(k\ne i\), is at distance at least \(d-\eps>d/4\) from \(x_i\), hence in the unbounded component, which contains everything outside \(B_{d/4}(x_i)\).

\emph{1. An open cluster that meets \(D_i\) and \(D_k\), \(k\ne i\), contains all vertices of \(\Gamma_i\).} An open path from \(D_i\) to \(D_k\) goes from the bounded to the unbounded component of \(\R^2\setminus\Gamma_i\); edges of \(\delta\Z^2\) meet only at vertices, so it visits a vertex of \(\Gamma_i\), and \(\Gamma_i\) is open.

\emph{2. No dual-open path joins \(D^*_i\) to \(D^*_k\), \(k\ne i\)}, by (P4a): such a path would cross \(\Gamma_i\).

\emph{3.} For \(i\ne k\) write \(i\sim k\) if some open cluster meets \(D_i\) and \(D_k\), and \(i\sim i\). On \(O\) this is an equivalence relation: if \(K\) realizes \(i\sim k\) and \(K'\) realizes \(k\sim l\), both contain the vertices of \(\Gamma_k\) by~1, so \(K=K'\) meets \(D_i\) and \(D_l\). Let \(\pi_\sim\) be its partition. For \(Q\in\fP^*_n\), \(\cY(Q;x)=\{Q\le\pi_\sim\}\) on \(O\): if one cluster meets all \(D_i\), \(i\in a\), all pairs in \(a\) are equivalent; conversely, if a block \(a\) with \(|a|\ge2\) lies in one class, fix \(i\in a\); the clusters realizing \(i\sim k\), \(k\in a\setminus\{i\}\), all contain the vertices of \(\Gamma_i\), so they are one cluster meeting every \(D_k\), \(k\in a\).

\emph{4.} On \(O\), \(E_\eps((\Pi,1);x)=\{\pi_\sim=\Pi\}\): mutual primal connection within the blocks of \(\Pi\) means \(i\sim k\) inside each block (under the second reading this is the same by~3), the absence of primal connections between blocks means \(i\not\sim k\) across blocks, and the absence of dual connections between blocks holds on \(O\) by~2.

\emph{5.} Hence on \(O\), \(\sum_{Q\ge\Pi}\mu(\Pi,Q)\one\{Q\le\pi_\sim\}=\sum_{\Pi\le Q\le\pi_\sim}\mu(\Pi,Q)=\one\{\pi_\sim=\Pi\}\) by Lemma~\ref{lem:L3} (the sum is empty if \(\Pi\not\le\pi_\sim\)). This is (a).

\emph{6.} For \(Q\ge\Pi\), \(\cY(Q;x)\subset\cY(\Pi;x)\subset\cM(\Pi;x)\), and \(E_\eps((\Pi,1);x)\subset\cM(\Pi;x)\) under both readings. With \(C_\Pi:=1+\sum_{Q\ge\Pi}|\mu(\Pi,Q)|\) and \(V_i:=O_i^c\), (a) gives
\[
 \Bigl|\sum_{Q\ge\Pi}\mu(\Pi,Q)\one_{\cY(Q;x)}-\one_{E_\eps((\Pi,1);x)}\Bigr|\le C_\Pi\,\one_{\cM(\Pi;x)}\sum_i\one_{V_i}.
\]
\(\cM(\Pi;x)\) is increasing and \(V_i\) is a decreasing event that depends on finitely many edges, so \(\phi[\cM(\Pi;x)\cap V_i]\le\phi[\cM(\Pi;x)]\phi[V_i]\) by (P2).

\emph{7. \(\phi[V_i]\le C(\eps/d)^{c_3}\).} Let \(r_j:=3^j\cdot2\eps\) for \(j=0,1,\dots,J\), with \(J\) maximal such that \(3\sqrt2\,r_J+2\delta<d/4\); since \(\eps\le d/16\), \(J+1\ge\log_3(d/(51\eps))\). A circuit realizing \(\mathrm{Circ}(v_i;r_j)\) has its points at \(|\cdot|_\infty\)-distance at least \(r_j\ge2\eps\) and Euclidean distance at most \(3\sqrt2\,r_j\) from \(v_i\), hence at distance in \((\eps,d/4)\) from \(x_i\), and it encloses \(v_i+[-r_j,r_j]^2\supset B_\eps(x_i)\); so it realizes \(O_i\). The edge sets of these events are disjoint, and \eqref{eq:circ} with successive conditioning gives \(\phi[V_i]\le(1-c_{\rm RSW})^{J+1}\le C(\eps/d)^{c_3}\); if no \(r_j\) is admissible, the bound holds trivially once \(C\ge51^{c_3}\).

Steps~6 and~7 give (b) with \(C_n:=n\,C\max_\Pi C_\Pi\).
\end{proof}

\section{The size of the disc events}\label{sec:size}

\begin{lemma}[Upper bound]\label{lem:L5}
There is an absolute \(C>0\) such that, if \(\min_{i\ne k}|x_i-x_k|\ge d\), \(|x_i-v_i|\le2\delta\), \(\eps\le d/(64K_0)\) and \(\eps\ge8\delta\), then \(\phi[\cM(\Pi;x)]\le C^n\pi(\eps/2,d)^n\) for every \(\Pi\in\fP^*_n\).
\end{lemma}

\begin{proof}
Put \(r:=d/8\). The boxes \(\Lambda_r(v_i)\) are pairwise disjoint, since \(|v_i-v_k|_\infty\ge(d-4\delta)/\sqrt2>2r\). Every point of \(D_\eps(x_k)\) is within \(2\eps\) of \(v_k\), so \(D_\eps(x_k)\subset\Lambda_{2\eps}(v_k)\), which lies outside \(\Lambda_r(v_i)\) for \(k\ne i\). On \(\cM(\Pi;x)\) every \(i\) lies in a block of size at least two, so some open path joins \(D_\eps(x_i)\) to some \(D_\eps(x_k)\), \(k\ne i\); up to its first vertex outside \(\Lambda_r(v_i)\) it realizes \(A_i:=\{\Lambda_{2\eps}(v_i)\lra\partial\Lambda_r(v_i)\text{ in }\Lambda_r(v_i)\}\). Let \(H\) be the disjoint union of the boxes \(\Lambda_r(v_i)\). Given the edges outside \(E(H)\), the law of \(E(H)\) is \(\phi^\zeta_H\) for an induced boundary condition \(\zeta\) (P2), which is dominated by the measure with all of \(\partial H\) wired (P1); the latter is the product of the measures \(\phi^1_{\Lambda_r(v_i)}\), since the two cluster counts differ by \(n-1\). Hence \(\phi[\bigcap_iA_i]\le\prod_i\phi^1_{\Lambda_r(v_i)}[A_i]\). A path realizing \(A_i\), up to its first vertex of \(\partial\Lambda_{r/K_0}(v_i)\), realizes \(A'_i:=\{\Lambda_{2\eps}(v_i)\lra\partial\Lambda_{r/K_0}(v_i)\text{ in }\Lambda_{r/K_0}(v_i)\}\), and \eqref{eq:mix2} gives \(\phi^1_{\Lambda_r(v_i)}[A'_i]\le2\pi(2\eps,r/K_0)\). Finally, by \eqref{eq:glue} twice and the bounded-ratio bound,
\[
 \pi(\eps/2,d)\ge c_{\rm RSW}\,\pi(\eps/2,6\eps)\,\pi(2\eps,d)\ge c_{\rm RSW}^2\,c(12)\,\pi(2\eps,r/K_0)\,\pi(\tfrac{r}{3K_0},d)\ge c\,\pi(2\eps,r/K_0),
\]
since \(d/(r/(3K_0))=24K_0\) is an absolute constant.
\end{proof}

For the lower bound we need disjoint corridors joining the discs of each block. A \emph{polygonal tree} is a union of finitely many closed segments of positive length, any two of which meet at most in a common endpoint, such that the graph whose edges are these segments is a tree.

\begin{lemma}\label{lem:forest}
Let \(F\subset\R^2\) be the union of finitely many pairwise disjoint sets, each a single point or a polygonal tree. Then any two points of \(\R^2\setminus F\) are joined by a polygonal path in \(\R^2\setminus F\).
\end{lemma}

\begin{proof}
Induction on the total number \(N\) of segments. If \(N=0\), then \(F\) is finite; for \(p,q\notin F\), the points \(r\) for which \([p,r]\) or \([r,q]\) meets \(F\) lie on finitely many lines, and \(p,r,q\) with \(r\) off these lines is the required path. Let \(N\ge1\). Choose a tree component of \(F\) with at least one segment and a leaf of it, that is an endpoint \(w\) lying in only one segment \(s=[v_0,w]\). Then \(F':=(F\setminus s)\cup\{v_0\}\) is of the same kind with \(N-1\) segments, and \(s\setminus\{v_0\}\) is disjoint from \(F'\). Let \(p,q\notin F\) and let \(\gamma\) be a polygonal path from \(p\) to \(q\) in \(\R^2\setminus F'\), given by induction; assume that \(\gamma\) meets \(s\). Put \(r_0:=\dist(\gamma,F')>0\); then \(\gamma\) meets \(s\) only in the closed subsegment \(s'\) of points at distance at least \(r_0/2\) from \(v_0\), and \(r_1:=\dist(s',F')>0\). Choose \(0<t<\min(r_0,r_1,\dist(p,s),\dist(q,s))/4\) and let \(P_t:=s'+[-t,t]^2\), a closed convex polygon. Its boundary \(\partial P_t\) is a polygonal Jordan curve disjoint from \(F'\), and the line through \(s\) meets it in two points, one beyond each end of \(s'\); the one beyond \(w\) is not on \(s\), and the other, \(c\), lies within \(\sqrt2t<r_0/2\) of the end of \(s'\) nearest \(v_0\), so \(\partial P_t\cap s=\{c\}\) and \(c\notin\gamma\). Let \(\alpha\) and \(\beta\) be the first and last points of \(\gamma\) in \(P_t\); they lie on \(\partial P_t\setminus\{c\}\), which is a polygonal arc. Replacing the part of \(\gamma\) between \(\alpha\) and \(\beta\) by the subarc of \(\partial P_t\setminus\{c\}\) joining them gives a polygonal path from \(p\) to \(q\) that avoids \(F'\) and \(s\).
\end{proof}

For a set \(S\subset\R^2\) and \(r>0\) let \(N_r(S):=\{z:\dist_\infty(z,S)\le r\}\) be the closed \(|\cdot|_\infty\)-neighbourhood. A \emph{grid} is a translate \(\mathbb G\) of the square lattice \(m\Z^2\), \(m>0\), with its edges; its lines are the horizontal and vertical lines through its vertices, and its closed squares are its faces.

\begin{lemma}[Templates]\label{lem:templates}
Fix \(n\in2\N\), \(d\in(0,1)\), an even partition \(\Pi\) of \([n]\) and \(K_1\ge100K_0\). There is a finite list of \emph{templates}, each consisting of a scale \(\eta>0\), points \(\bar x\in(\R^2)^n\), a grid \(\mathbb G\) of mesh \(m:=128n\eta\), finite subtrees \(T_a\) of \(\mathbb G\) (\(a\in\Pi\)) and segments \(\sigma_i\) (\(i\in[n]\)), with the following property. For every \(x\) with \(\min_{i\ne k}|x_i-x_k|\ge d\) and \(\max_{i,k}|x_i-x_k|\le2/d\), some template of the list, translated by \(x_1-\bar x_1\) (we keep the names), satisfies:
\begin{description}
\item[(T1)] \(|x_i-\bar x_i|\le\eta/(100K_1)\) for every \(i\);
\item[(T2)] every \(\bar x_i\) is at distance at least \(m/(4n)=32\eta\) from every line of \(\mathbb G\); for \(i\in a\), \(\sigma_i\) is the horizontal segment from \(\bar x_i\) to the nearest vertical line of \(\mathbb G\), and it ends at a point \(p_i\) of a vertical edge \(e_i\) of \(T_a\) at distance at least \(32\eta\) from both endpoints of \(e_i\); we put \(\widehat T_a:=T_a\cup\bigcup_{i\in a}\sigma_i\);
\item[(T3)] the trees \(T_a\) are pairwise vertex-disjoint, \(\dist(\widehat T_a,\widehat T_b)\ge m/2\) for \(a\ne b\), and \(\widehat T_a\) does not meet the closed square of \(\mathbb G\) that contains \(\bar x_k\), for \(k\notin a\);
\item[(T4)] split each \(e_i\) at \(p_i\) into two segments; then any two of the resulting segments of \(\widehat T_a\) (grid edges, halves of the \(e_i\), and the \(\sigma_i\)) that share no endpoint are at distance at least \(32\eta\).
\end{description}
Moreover, for \(0<r\le8\eta\), \(N_r(\widehat T_a)\) is a closed topological disc bounded by a Jordan polygon with axis-parallel sides, and \(N_{8\eta}(\widehat T_a)\cap N_{8\eta}(\widehat T_b)=\varnothing\) for \(a\ne b\).
\end{lemma}

\begin{proof}
Let \(\mathcal K:=\{x:x_1=0,\ \min_{i\ne k}|x_i-x_k|\ge d,\ \max_{i,k}|x_i-x_k|\le2/d\}\), a compact set; translating by \(x_1\), it suffices to treat \(x\in\mathcal K\). Fix \(\bar x\in\mathcal K\).

\emph{(1) Continuum trees.} We build pairwise disjoint polygonal trees \(\tau_a\) (\(a\in\Pi\)) with \(\bar x_i\in\tau_a\) for \(i\in a\) and \(\bar x_k\notin\tau_a\) for \(k\notin a\), adding the points one at a time. Let \(\bar x_i\) be the next point and \(a\) its block. If no point of \(a\) has been added, put \(\tau_a:=\{\bar x_i\}\). Otherwise let \(F\) be the union of the trees of the other blocks and of the points not yet added other than \(\bar x_i\); it is as in Lemma~\ref{lem:forest} and disjoint from \(\tau_a\cup\{\bar x_i\}\). Lemma~\ref{lem:forest} gives a polygonal path from \(\bar x_i\) to a point of \(\tau_a\) avoiding \(F\); cut it at its first point \(y\) in \(\tau_a\) and erase its loops to obtain a simple polygonal arc meeting \(\tau_a\) only at \(y\). Its union with \(\tau_a\), with the segment of \(\tau_a\) containing \(y\) subdivided at \(y\), is a polygonal tree avoiding \(F\). After all points are added, compactness gives \(s=s(\bar x)>0\) with \(\dist(\tau_a,\tau_b)\ge4s\) for \(a\ne b\), \(\dist(\tau_a,\bar x_k)\ge4s\) for \(k\notin a\), and \(s\le d/8\).

\emph{(2) Grid.} Let \(\eta=\eta(\bar x)>0\) be such that \(m:=128n\eta\le s/10\). For each coordinate and each \(i\), the offsets of \(\mathbb G\) (modulo \(m\)) for which \(\bar x_i\) is within \(m/(4n)\) of a line of \(\mathbb G\) in that direction form a set of measure \(m/(2n)\); the \(n\) such sets do not cover \([0,m)\), so we can choose \(\mathbb G\) with (T2) for the points.

\emph{(3) Grid trees.} Let \(\mathcal S_a\) be the set of closed squares of \(\mathbb G\) that meet \(\tau_a\), and \(H_a\) the subgraph of \(\mathbb G\) formed by their sides and corners. The union of the squares of \(\mathcal S_a\) is connected, because each of them meets the connected set \(\tau_a\), which they cover; two intersecting closed squares share a corner; so the finitely many squares form a connected intersection graph, and \(H_a\) is connected. For \(i\in a\), the square of \(\bar x_i\) is in \(\mathcal S_a\), so its vertical side \(e_i\) nearest to \(\bar x_i\) is an edge of \(H_a\). Points of one block are at distance at least \(d\), and squares have diameter \(\sqrt2m\le d/50\), so the edges \(e_i\), \(i\in a\), are pairwise at distance at least \(d/2\); let \(T_a\) be a spanning tree of \(H_a\) that contains them, and let \(\sigma_i\), \(p_i\) be as in (T2). The distance from \(p_i\) to the endpoints of \(e_i\) is the distance from \(\bar x_i\) to the horizontal lines of \(\mathbb G\), at least \(32\eta\). Every point of \(\widehat T_a\) lies in a square of \(\mathcal S_a\), hence within \(\sqrt2m\) of \(\tau_a\). So \(\dist(\widehat T_a,\widehat T_b)\ge4s-2\sqrt2m\ge3s\ge m/2\), and the square of \(\bar x_k\), \(k\notin a\), is disjoint from every square of \(\mathcal S_a\), as \(4s>2\sqrt2m\). This proves (T3).

\emph{(4) (T4).} Grid edges that share no endpoint are at distance at least \(m\), and a half of \(e_i\) is at distance at least \(32\eta\) from every grid edge that does not contain its corner endpoint. The stub \(\sigma_i\) lies in the square of \(\bar x_i\), at distance at least \(32\eta\) from its horizontal sides and at least \(m/2\) from its other vertical side, so it is at distance at least \(32\eta\) from every grid edge other than \(e_i\), and it meets \(e_i\) only at \(p_i\), the common endpoint of the two halves. Different stubs and different edges \(e_i\) of one block are at distance at least \(d/2\).

\emph{(5) Uniformity.} For \(x\in\mathcal K\) with \(\max_i|x_i-\bar x_i|<\eta(\bar x)/(100K_1)\), the template of \(\bar x\) satisfies (T1)--(T4). These open sets cover \(\mathcal K\); a finite subcover gives the list.

\emph{Neighbourhoods.} Segments of \(\widehat T_a\) that share no endpoint are at \(|\cdot|_\infty\)-distance at least \(32\eta/\sqrt2>2r\), so their \(r\)-neighbourhoods are disjoint. We induct on the number of segments, removing a leaf segment \(s=[v_0,w]\) attached at \(v_0\) to the rest \(R\). For a segment \(s''\subset R\) at \(v_0\), \(N_r(s)\cap N_r(s'')\) is the square \(N_r(v_0)\), as both segments are axis-parallel and longer than \(r\). So \(N_r(\widehat T_a)=N_r(R)\cup L\), where \(L\) is the closure of \(N_r(s)\setminus N_r(v_0)\), a closed rectangle that meets \(N_r(R)\) exactly in the side of \(N_r(v_0)\) facing \(w\); this side lies on the boundary of both sets. The union of two closed polygonal discs that meet exactly in a common boundary segment is a closed polygonal disc, which proves the claim. Disjointness for \(a\ne b\) follows from (T3), since \(m/2=64n\eta>16\sqrt2\eta\).
\end{proof}

\begin{lemma}[Lower bound]\label{lem:L6}
For \(n\in2\N\) and \(d\in(0,1)\) there are \(c(n,d)>0\), \(\eps_1(n,d)>0\) and an absolute \(u_2\ge8\) such that for all \(x\) with \(\min_{i\ne k}|x_i-x_k|\ge d\) and \(\max_{i,k}|x_i-x_k|\le2/d\), all \(v\) with \(|x_i-v_i|\le2\delta\), all \(\eps\le\eps_1\), \(\delta\le\eps/u_2\) and every even partition \(\Pi\), under either reading,
\[
 \phi[E_\eps((\Pi,1);x)]\ge c(n,d)\,\pi(\eps/2,d)^n .
\]
\end{lemma}

\begin{proof}
Take the template of Lemma~\ref{lem:templates} for \(x\), with scale \(\eta\), and put \(\eta_1:=\eta/K_1\) with \(K_1:=100K_0\), \(\eps_1:=\min\eta_1/100\) over the finite list. By (T1), \(|v_i-\bar x_i|\le2\delta+\eta_1/100\le\eta_1/50\). Put \(N'_a:=N_{4\eta}(\widehat T_a)\) and \(N_a:=N_{7\eta}(\widehat T_a)\); these are closed discs, pairwise disjoint over \(a\). We use the following events.
\begin{itemize}
\item \(\mathrm{Arm}_i:=\{D_\eps(x_i)\lra\partial\Lambda_{6\eta_1}(v_i)\text{ in }\Lambda_{6\eta_1}(v_i)\}\), increasing. Every point of \(\Lambda_{\eps/2}(v_i)\) is within \(\eps/\sqrt2+2\delta\le\eps\) of \(x_i\), so \(D_\eps(x_i)\supset\Lambda_{\eps/2}(v_i)\); also \(D_\eps(x_i)\subset\Lambda_{2\eps}(v_i)\subset\Lambda_{2\eta_1}(v_i)\).
\item \(\mathrm{Circ}_i:=\mathrm{Circ}(v_i;2\eta_1)\), increasing; its circuit \(\Gamma^{\rm loc}_i\) lies in \(\Lambda_{6\eta_1}(v_i)\) and encloses \(v_i+[-2\eta_1,2\eta_1]^2\).
\item \(\mathrm{Cor}_a\), increasing: open crossings of the following axis-parallel rectangles and squares. (i) For \(i\in a\), with \(u_i=\pm(1,0)\) the direction of \(\sigma_i\), the rectangle of width \(\eta_1\) centred on the line of \(\sigma_i\) that runs from \(\bar x_i-\frac{\eta_1}2u_i\) to \(p_i+\frac\eta2u_i\), crossed long-way; its starting side lies in \(\Lambda_{\eta_1}(v_i)\), and its aspect ratio is at most \(66nK_1\). (ii) For each edge \(e=[w,w+mu]\) of \(T_a\), with \(u\) a unit vector and \(u^\perp\) its rotation by \(\pi/2\), and \(j=0,\dots,128n-1\), the rectangle \(R_{e,j}:=\{w+t_1u+t_2u^\perp:(j-\frac12)\eta\le t_1\le(j+\frac32)\eta,\ |t_2|\le\frac\eta2\}\), crossed long-way, and the overlap square \(R_{e,j}\cap R_{e,j+1}\), crossed in the direction \(u^\perp\). (iii) For each vertex \(w\) of \(T_a\), the square \(w+[-\frac\eta2,\frac\eta2]^2\), crossed in both directions.
\item \(\mathrm{Sep}_a\), decreasing: subdivide each side of the axis-parallel Jordan polygon \(\partial N_{5.5\eta}(\widehat T_a)\) into segments \(J\) of lengths at most \(2\eta\); the event is that each rectangle \(N_{\eta/2}(J)\) has a dual-open long-way crossing, and that each square \(w+[-\frac\eta2,\frac\eta2]^2\), \(w\) an endpoint of some \(J\), has dual-open crossings in both directions.
\end{itemize}
Let \(I:=\bigcap_i(\mathrm{Arm}_i\cap\mathrm{Circ}_i)\cap\bigcap_a\mathrm{Cor}_a\) and \(D:=\bigcap_a\mathrm{Sep}_a\).

\emph{Connections inside a block.} Let \(i\in a\). A path realizing \(\mathrm{Arm}_i\) starts inside \(\Gamma^{\rm loc}_i\) and ends at a vertex of \(\partial\Lambda_{6\eta_1}(v_i)\) on or outside it, so it meets \(\Gamma^{\rm loc}_i\). The crossing (i) starts in \(\Lambda_{\eta_1}(v_i)\) and ends at distance at least \(32\eta-\eta_1>6\eta_1+\eta_1/50\) from \(v_i\), so it meets \(\Gamma^{\rm loc}_i\) too. Consecutive rectangles \(R_{e_i,j}\) are shifted by \(\eta\) along \(e_i\) and have length \(2\eta\), and \(p_i\) is at distance at least \(32\eta\) from the endpoints of \(e_i\); so for some \(j\) the extent of \(R_{e_i,j}\) along \(e_i\) contains the interval of length \(\eta_1\) centred at \(p_i\) with a margin of at least \(\eta/2-\eta_1/2\) on both sides. The rectangle (i) contains the part of the stub line within \(\eta_1/2\), and it extends \(\eta/2\) beyond the line of \(e_i\), so its crossing contains a crossing of \(R_{e_i,j}\) between its long sides, which meets the long-way crossing of \(R_{e_i,j}\). Along an edge \(e\), the long-way crossing of \(R_{e,j}\) contains a crossing of the overlap square \(R_{e,j}\cap R_{e,j+1}\) in direction \(u\), which meets the crossing of that square in direction \(u^\perp\), which in turn meets the long-way crossing of \(R_{e,j+1}\). At a vertex \(w\), the long-way crossing of the rectangle of each edge at \(w\) that contains \(w+[-\frac\eta2,\frac\eta2]^2\) contains a crossing of \(w+[-\frac\eta2,\frac\eta2]^2\) in the direction of that edge, and it meets the crossing of that square in the other direction. Since \(T_a\) is connected, all these crossings, the circuits \(\Gamma^{\rm loc}_i\) and the arms lie in one open cluster, which therefore meets \(D_\eps(x_i)\) for all \(i\in a\), under both readings.

\emph{Separation between blocks.} On \(\mathrm{Sep}_a\) there is a dual-open circuit \(\Gamma'\) within \(\delta\) of \(N_{6\eta}(\widehat T_a)\setminus\Int N_{5\eta}(\widehat T_a)\) that encloses \(\widehat T_a\). Indeed, let \(w_1,\dots,w_M\) be the endpoints of the segments \(J_k=[w_k,w_{k+1}]\) in cyclic order along the Jordan polygon \(P:=\partial N_{5.5\eta}(\widehat T_a)\), and put \(S_k:=w_k+[-\frac\eta2,\frac\eta2]^2\) and \(C_k:=N_{\eta/2}(J_k)\), a convex rectangle containing \(S_k\) and \(S_{k+1}\). The curve inside \(C_k\) carried by its dual-open long-way crossing crosses \(S_k\) and \(S_{k+1}\) in the direction of \(J_k\), and inside \(S_k\) the crossings coming from \(C_{k-1}\) and \(C_k\) are joined through the two crossings of \(S_k\). Taking the full dual edges that carry these curves, we obtain a closed walk \(\Gamma\) of dual-open edges whose \(k\)-th piece runs in the \(\delta\)-neighbourhood \(C_k^\delta\) of \(C_k\) from a point of \(S_k\) to a point of \(S_{k+1}\). Parametrize \(P\) so that its \(k\)-th piece is \(J_k\). Corresponding points of \(\Gamma\) and \(P\) lie in the same convex set \(C_k^\delta\), which is at \(|\cdot|_\infty\)-distance at least \(5\eta-\delta\) from \(\widehat T_a\); so for every \(z_0\in\widehat T_a\) the straight-line homotopy from \(\Gamma\) to \(P\) avoids \(z_0\), and the winding number of \(\Gamma\) about \(z_0\) equals that of \(P\), which is \(\pm1\). A closed walk on the dual lattice splits into simple cycles whose winding numbers add, so some simple dual-open cycle \(\Gamma'\) has nonzero winding number about \(z_0\), that is, encloses \(z_0\); it lies in \(\{5\eta-\delta\le\operatorname{dist}_\infty(\cdot,\widehat T_a)\le6\eta+\delta\}\). The closed discs \(N'_a\) and \(N_a\) are disjoint from \(\Gamma'\); \(N'_a\) is connected and contains \(z_0\), so it is enclosed by \(\Gamma'\), and \(\R^2\setminus N_a\), being connected and unbounded, lies outside it. Let \(i\in a\) and \(k\in b\ne a\). Then \(D_\eps(x_i)\subset\Lambda_{2\eta_1}(v_i)\subset N'_a\). The point \(\bar x_k\) is at distance at least \(32\eta\) from the boundary of its grid square, which \(\widehat T_a\) does not meet (T3), and \(D_\eps(x_k)\) lies within \(\eta\) of \(\bar x_k\); so \(D_\eps(x_k)\) is at \(|\cdot|_\infty\)-distance at least \(31\eta>7\eta\) from \(\widehat T_a\), that is, outside \(N_a\). By (P4a), no open path joins \(D_\eps(x_i)\) to \(D_\eps(x_k)\). No dual-open path joins \(D^*_\eps(x_i)\) to \(D^*_\eps(x_k)\) either: \(\Gamma^{\rm loc}_i\) encloses \(B_\eps(x_i)\) and lies in \(\Lambda_{6\eta_1}(v_i)\), which does not meet \(B_\eps(x_k)\), so such a path would cross the open circuit \(\Gamma^{\rm loc}_i\). Hence \(I\cap D\subset E_\eps((\Pi,1);x)\).

\emph{Probability.} Let \(R_I\) be the set of edges with both endpoints in \(\bigcup_a\Int N'_a\). All pieces of \(I\) lie in \(N_{2\eta}(\widehat T_a)\cup\Lambda_{6\eta_1}(v_i)\), at \(|\cdot|_\infty\)-distance at least \(2\eta\) from \(\partial N'_a\), so \(I\) depends only on the edges of \(R_I\); the dual edges used by \(D\) cross primal edges within \(\delta\) of \(N_{6\eta}(\widehat T_a)\setminus\Int N_{5\eta}(\widehat T_a)\), so \(D\) depends only on edges outside \(R_I\). Given the edges outside \(R_I\), the law of \(R_I\) is a random-cluster measure on the graph spanned by \(R_I\) with an induced boundary condition (P2), which dominates the free measure \(\phi^0_{R_I}\) (P1). By FKG for \(\phi^0_{R_I}\),
\[
 \phi[I\mid\text{edges outside }R_I]\ge\phi^0_{R_I}[I]\ge\prod_{\text{pieces}}\phi^0_{R_I}[\text{piece}].
\]
Each rectangle or square crossing has \(\phi^0_{R_I}\)-probability at least \(c(n,d,K_1)>0\) by (RSW), since the aspect ratios are at most \(66nK_1\) and \(R_I\) contains every rectangle enlarged by its shorter side. Each \(\mathrm{Circ}_i\) has probability at least \(c_{\rm RSW}\) by \eqref{eq:circ}. For \(\mathrm{Arm}_i\): \(\Lambda_{6K_0\eta_1}(v_i)\subset\Int N'_a\) because \(6K_0\eta_1+\eta_1/50<4\eta\); the free measure on \(R_I\) is the product of the free measures on the components of \(R_I\); so \eqref{eq:mix2}, applied to the component that contains \(\Lambda_{6K_0\eta_1}(v_i)\), gives
\[
 \phi^0_{R_I}[\mathrm{Arm}_i]\ge\tfrac12\,\phi[\mathrm{Arm}_i]\ge\tfrac12\,\pi(\eps/2,6\eta_1)\ge\tfrac12\,\pi(\eps/2,d),
\]
using \(6\eta_1\le d\) (since \(\eta\le s/1280\le d/10240\)). The number of pieces is bounded in terms of the template. Hence \(\phi[I\cap D]\ge\phi[D]\cdot c(n,d)\pi(\eps/2,d)^n\). Finally \(\phi[D]\ge c(n,d)\) by (P2) for decreasing events: each dual crossing in \(\mathrm{Sep}_a\) has probability at least \(c(3)\) by the bound on dual crossings of rectangles of Section~\ref{sec:rsw}, and their number is bounded in terms of the template. All constants are minima over the finite list of templates.
\end{proof}

\section{Proofs of Theorem A and Corollary B}\label{sec:proofA}

\begin{proof}[Proof of \textup{(A0)}]
Let \(\rho:=\eps+2\delta\le2\eps\) and \(d_0:=d/8\), and choose \(c_*\) so small that \(\eps/d\le c_*\) implies \((\rho/d_0)^{1/3}\le1/K_2\) and \(16\eps\le d\), and \(u_*\ge\max(u_1,2)\). Then \(|v_i-v_k|\ge d-4\delta\ge4d_0\), the sets \(D_k:=D_\eps(x_k)\) satisfy \(v_k\in D_k\subset\Lambda_\rho(v_k)\), and \(D_k-v_k=D_\eps(s_k)\) with \(s_k:=x_k-v_k\), because \(v_k\in\delta\Z^2\). By Lemma~\ref{lem:L3}, Lemma~\ref{lem:L1} and Lemma~\ref{lem:L2}(b), whose local factors coincide (\(\theta_k=\theta(d_0;s_k)\)),
\[
 \phi[\cG(\Pi;v)]=\sum_{Q\ge\Pi}\mu(\Pi,Q)\phi[\cC(Q;v)]=\Theta\sum_{Q\ge\Pi}\mu(\Pi,Q)(1+\eta'_Q)\,\phi[\cY(Q;x)],\qquad|\eta'_Q|\le C_n(\eps/d)^{c_1}.
\]
Lemma~\ref{lem:L4}(b) and \(\phi[\cY(Q;x)]\le\phi[\cM(\Pi;x)]\) for \(Q\ge\Pi\) give
\[
 \bigl|\phi[\cG(\Pi;v)]-\Theta\,\phi[E_\eps((\Pi,1);x)]\bigr|\le\Theta\Bigl(C_n(\eps/d)^{c_3}+C_n(\eps/d)^{c_1}\sum_{Q\ge\Pi}|\mu(\Pi,Q)|\Bigr)\phi[\cM(\Pi;x)],
\]
which is (A0) with \(c:=\min(c_1,c_3)\). Only the minimal distance was used.
\end{proof}

\begin{proof}[Proof of \textup{(A1)}]
Let \(\eps_0\le\min(c_*d,\ d/(64K_0),\ \eps_1(n,d))\) and \(u_0\ge\max(u_*,u_2,8)\). By Lemmas~\ref{lem:L5} and~\ref{lem:L6}, \(\phi[\cM(\Pi;x)]\le C(n,d)\phi[E_\eps((\Pi,1);x)]\). So (A0) gives \(\phi[\cG(\Pi;v)]=\Theta\,\phi[E_\eps((\Pi,1);x)](1+\varsigma)\) with \(|\varsigma|\le C(n,d)\eps^c\). Decreasing \(\eps_0\) so that \(C(n,d)\eps_0^c\le\frac12\), we get \(\Theta\,\phi[E_\eps((\Pi,1);x)]\le2\phi[\cG(\Pi;v)]\), hence \(|\phi[\cG(\Pi;v)]-\Theta\,\phi[E_\eps((\Pi,1);x)]|\le2C(n,d)\eps^c\phi[\cG(\Pi;v)]\).
\end{proof}

\begin{proof}[Proof of \textup{(A2)}]
Let \(\tau\omega^*\) be as in (P3); it has law \(\phi\). A dual edge \(f+h\) of \(\tau\omega^*\) is dual-open if and only if the primal edge \(f+(\delta,\delta)\) is open in \(\omega\). Hence dual connections of \(\omega\) between dual vertices \(w+h\) are primal connections of \(\tau\omega^*\) between the vertices \(w\), and primal connections of \(\omega\) between vertices \(w\) are dual connections of \(\tau\omega^*\) between the dual vertices \(w-h\) (note \(2h\in\delta\Z^2\)). Under this correspondence \(\cG^*(\Pi;v+h)\) for \(\omega\) becomes \(\cG(\Pi;v)\) for \(\tau\omega^*\), and \(D^*_\eps(x_i)\), \(D_\eps(x_i)\) become \(D_\eps(x_i-h)\), \(D^*_\eps(x_i-h)\), so \(E_\eps((\Pi,0);x)\) becomes \(E_\eps((\Pi,1);x-h)\). Therefore
\[
 \phi[\cG^*(\Pi;v+h)]=\phi[\cG(\Pi;v)],\qquad\phi[E_\eps((\Pi,0);x)]=\phi[E_\eps((\Pi,1);x-h)],
\]
and (A2) is (A1) for the configuration \(x-h\), which has the same mutual distances, with the same lattice points \(v\); its hypothesis \(|(x_i-h)-v_i|\le2\delta\) is the one assumed in (A2).
\end{proof}

\begin{proof}[Proof of Corollary~B]
(i) For \(x\in(\delta\Z^2)^n\) take \(v=x\); all offsets vanish and (A1) is \eqref{eq:cx311} for \(P=(\Pi,1)\).

(ii) Let \(v_i:=(x_i)_\delta\), so \(s_i:=x_i-v_i\in Q_\delta\), \(|s_i|\le\delta/\sqrt2\) and \(|s_i-h|\le\sqrt2\delta\). For \(P=(\Pi,1)\) put \(\Theta:=\prod_ig_{\eps,\delta}(s_i)\) and use (A1); for \(P=(\Pi,0)\) put \(\Theta:=\prod_ig_{\eps,\delta}(s_i-h)\) and use (A2). In both cases \(E_0(P)\) is the corresponding point event, \(\Theta\,\phi[E_\eps(P)]\le2\phi[E_0(P)]\), and \(\Theta=g_\eps(\delta)^n(1+\vartheta)\). If \(\kappa:=\kappa(\eps/\delta)\le1/(2^{n+1}n)\), then \(|\vartheta|\le(1+\kappa)^n-1\le2^nn\kappa\le\frac12\), and
\[
 \bigl|\phi[E_0(P)]-g_\eps(\delta)^n\phi[E_\eps(P)]\bigr|\le\bigl|\phi[E_0(P)]-\Theta\,\phi[E_\eps(P)]\bigr|+|\vartheta|\,\frac{\Theta\,\phi[E_\eps(P)]}{1+\vartheta}\le\bigl(C\eps^c+2^{n+2}n\kappa\bigr)\phi[E_0(P)].
\]
If \(\kappa>1/(2^{n+1}n)\), Lemma~\ref{lem:L2}(c) gives \(g_\eps(\delta)^n\le c_\flat^{-n}\Theta\), so the left side is at most \((1+2c_\flat^{-n})\phi[E_0(P)]\le(1+2c_\flat^{-n})2^{n+1}n\kappa\,\phi[E_0(P)]\). This is (ii) with \(C_n:=\max(2^{n+2}n,(1+2c_\flat^{-n})2^{n+1}n)\).

(iii) The terms are nonnegative; sum (ii) over \(P\in\cP_+\).
\end{proof}

\section{Disc-centre regularity}\label{sec:CR}

We recall the objects of \cite{cx} used in Proposition~C. For \(\xi\in\{\pm1\}^n\) and \(\tau\in2\Z\), \(\Xi_\tau:=\{\xi:\sum_i\xi_i=\tau\}\) \cite[(3.7)]{cx}; \(F_{x,\xi,\eps}:=\sum_i\frac{\xi_i}{2\eps^2}\one_{B_\eps(x_i)}\) \cite[(3.6)]{cx}; \(A_F(L):=\prod_{\ell\in L}\cos(\int_{\Int(\ell)}F)\) for the set \(L\) of interface loops of \(\omega\) \cite[(3.2)--(3.3)]{cx}; \(a(\xi,P):=(-1)^{\sum_jb_jp_j}\) with \(b_j:=\frac12\sum_{i\in P_j}\xi_i\) \cite[(3.8)]{cx}; \(\cP\) is the set of all patterns; and \(c_\delta(\eps)\) is the deterministic factor of \cite[(4.1)]{cx}. Step (A) of \cite[p.~6]{cx} reads: \emph{``\(\phi_{\delta\Z^2}[A_{F_{x,\xi,\eps}}(L)]=c_\delta(\eps)^n\sum_{P\in\cP}a(\xi,P)\phi_{\delta\Z^2}[E_\eps(P)]+O(\eps^{n/8+c+o_{\delta/\eps}(1)})\), uniformly in \(x\in X(n,d)\), for each \(\xi\in\Xi_\tau\) with \(\tau\in4\Z\)''}, with the clarification \emph{``\(|O(\eps^{n/8+c+o_{\delta/\eps}(1)})|\le C\eps^{n/8+c+o_{\delta/\eps}(1)}\) uniformly in \(x\in X(n,d)\), for every \(0<\delta<\eps<d/2\), where \(o_{\delta/\eps}(1)\) only depends on \(\delta/\eps\) and vanishes as \(\delta/\eps\) tends to 0.''} Lemma~4.5 of \cite[p.~10]{cx} reads: \emph{``For every \(n\in2\N\), \(\xi\in\Xi_0\), distinct points \(x_1,\dots,x_n\in\R^2\), and \(0<\eps\le\min_{i\ne j}\{|x_i-x_j|\}/2\)''}, with \(F_{x,\xi,\eps}\) as above,
\begin{align*}
 \lim_{\delta\to0}\phi_{\delta\Z^2}[A_{F_{x,\xi,\eps}}(L)]&=\exp\Bigl(\frac1{2\pi^2}\iint F_{x,\xi,\eps}(z)F_{x,\xi,\eps}(z')\log|z-z'|\,dz\,dz'\Bigr)\\
 &=\eps^{\frac n8}e^{nc_0}\prod_{1\le i<j\le n}\Bigl(|x_i-x_j|^{\frac{\xi_i\xi_j}4}e^{2\xi_i\xi_jc_\eps(x_i-x_j)}\Bigr),
\end{align*}
\emph{``where the convergence is uniform over \((x_1,\dots,x_n)\in(\R^2)^n\) satisfying \(\max_i|x_i|\le1/d\) for any \(d\in(0,1)\)''}, with \(c_\eps(v):=\frac1{8\pi^2}\iint_{B_1(0)\times B_1(0)}\log\frac{|v+\eps(z-z')|}{|v|}\,dz\,dz'\) and \(|c_\eps(v)|\le\eps/(4(|v|-2\eps))\) for \(2\eps<|v|\) \cite[(4.14)]{cx}; here \(c_0\) is an absolute constant. Chen and Xia derive (A) from their Lemma~4.3 together with \cite[Proposition~3.5 and Lemma~3.3]{cdh} (their Proposition~4.2 and Lemma~4.1), and Lemma~4.5 from their Theorem~3.2, which is \cite[Theorem~3.1]{cdh}, and their Lemma~B.1 \cite[pp.~7--10]{cx}; these derivations do not use (3.11). We did not check them.

\begin{proof}[Proof of Proposition~C]
Fix \(d=\frac12\) and \(\bar x:=((0,0),(1,0))\). Let \(\eps\le\min(\eps_0(2,\frac12),\frac18)\), let \(\delta\le\min(\eps/u_0(2,\frac12),\frac1{100})\), and let \(v=(v_1,v_2)\in(\delta\Z^2)^2\) with \(|v_k-\bar x_k|\le\delta\). Let \(\bar Q:=[-\frac12,\frac12]^2\) and \(h_1:=(\frac12,\frac12)\). For \(\sigma=(\sigma_1,\sigma_2)\in\bar Q^2\) put \(x(\sigma):=(v_1+\delta\sigma_1,v_2+\delta\sigma_2)\). Then \(x(\sigma)\in X(2,\frac12)\), \(|x(\sigma)_k-\bar x_k|\le2\delta\), the offsets \(\delta\sigma_k\) satisfy \(|\delta\sigma_k|\le2\delta\) and \(|\delta\sigma_k-h|\le\sqrt2\delta\le2\delta\), and \(\eps\le|x(\sigma)_1-x(\sigma)_2|/2\).

\emph{Step 1: the loop observable.} For \(n=2\) the only even partition is \(\{\{1,2\}\}\), so \(\cP=\cP_+=\{P^1,P^0\}\) with \(P^s:=(\{\{1,2\}\},s)\); \(\Xi_\tau\ne\varnothing\) with \(\tau\in4\Z\) forces \(\tau=0\); and \(a(\xi,P)=1\) for \(\xi\in\Xi_0\), since \(b_1=\frac12(\xi_1+\xi_2)=0\). Summing (A) over the two elements of \(\Xi_0\) gives, with \(\cS(x):=\sum_{\xi\in\Xi_0}\phi[A_{F_{x,\xi,\eps}}(L)]\),
\[
 2c_\delta(\eps)^2\bigl(\phi[E_\eps(P^1;x(\sigma))]+\phi[E_\eps(P^0;x(\sigma))]\bigr)=\cS(x(\sigma))+\mathrm{err}(\sigma),\qquad|\mathrm{err}(\sigma)|\le2C_A\eps^{\frac14+c_A+o_{\delta/\eps}(1)},
\]
where \(c_A,C_A\) are the constants of (A) for \(n=2\), \(d=\frac12\).

\emph{Step 2: Theorem~A at \(n=2\).} Here \(E_\eps(P^1;x)=\{D_\eps(x_1)\lra D_\eps(x_2)\}\), \(E_\eps(P^0;x)=\{D^*_\eps(x_1)\lra^*D^*_\eps(x_2)\}\), \(\cG(\{\{1,2\}\};v)=\{v_1\lra v_2\}\), and \(\varrho(v):=\phi[v_1\lra v_2]=\phi[v_1+h\lra^*v_2+h]>0\) by (A2). With \(\beta:=1/g_{\eps,\delta}\), (A1) and (A2) give
\[
 \phi[E_\eps(P^1;x(\sigma))]+\phi[E_\eps(P^0;x(\sigma))]=\varrho(v)\,W_\delta(\sigma)\,(1+r(\sigma)),\qquad|r(\sigma)|\le2C\eps^c,
\]
where \(W_\delta(\sigma):=\beta(\delta\sigma_1)\beta(\delta\sigma_2)+\beta(\delta\sigma_1-h)\beta(\delta\sigma_2-h)\) and \(C,c\) are the constants of Theorem~A for \(n=2\), \(d=\frac12\).

\emph{Step 3: ratios.} For \(\delta\) small the right side of the identity of Step~1 is positive, by the estimates below, so \(c_\delta(\eps)\ne0\). For \(\sigma,\sigma'\in\bar Q^2\) the factors \(2c_\delta(\eps)^2\) and \(\varrho(v)\) therefore cancel:
\[
 \frac{W_\delta(\sigma)}{W_\delta(\sigma')}=\frac{1+r(\sigma')}{1+r(\sigma)}\cdot\frac{\cS(x(\sigma))+\mathrm{err}(\sigma)}{\cS(x(\sigma'))+\mathrm{err}(\sigma')}.
\]
By Lemma~4.5 of \cite{cx}, applied with \(n=2\) and \(d=\frac12\), \(\eps^{-1/4}\cS(x)\to\mathcal L_\eps(x):=2e^{2c_0}|x_1-x_2|^{-1/4}e^{-2c_\eps(x_1-x_2)}\) as \(\delta\to0\), uniformly over \(\max_i|x_i|\le2\), \(|x_1-x_2|\ge2\eps\). The function \(\mathcal L_\eps\) is continuous and positive there, and \(x(\sigma)\to\bar x\) uniformly in \(\sigma\) as \(\delta\to0\). Hence \(\sup_{\sigma,\sigma'}|\cS(x(\sigma))/\cS(x(\sigma'))-1|\to0\) as \(\delta\to0\). Moreover \(\mathcal L_\eps(\bar x)=2e^{2c_0}e^{-2c_\eps((-1,0))}\ge e^{2c_0}\) for \(\eps\le\frac18\) by \cite[(4.14)]{cx}, and \(o_{\delta/\eps}(1)\to0\) as \(\delta\to0\) at fixed \(\eps\), so \(\limsup_{\delta\to0}\sup_\sigma|\mathrm{err}(\sigma)|/\cS(x(\sigma))\le2C_Ae^{-2c_0}\eps^{c_A}\). Therefore
\begin{equation}\label{eq:CR-limsup}
 \limsup_{\delta\to0}\ \sup_{\sigma,\sigma'\in\bar Q^2}\Bigl|\frac{W_\delta(\sigma)}{W_\delta(\sigma')}-1\Bigr|\le C'\eps^{c'},\qquad c':=\min(c,c_A),
\end{equation}
with \(C'\) independent of \(\eps\).

\emph{Step 4: scaling.} Put \(u:=\eps/\delta\) and \(\beta_u:=1/g_{u,1}\). By \eqref{eq:g-scaling}, \(W_\delta(\sigma)=W^{(u)}(\sigma):=\beta_u(\sigma_1)\beta_u(\sigma_2)+\beta_u(\sigma_1-h_1)\beta_u(\sigma_2-h_1)\), which depends on \(u\) and \(\sigma\) only. Let \(\mathsf F(u):=\sup_{\sigma,\sigma'\in\bar Q^2}|W^{(u)}(\sigma)/W^{(u)}(\sigma')-1|\). At fixed \(\eps\), \(\delta\to0\) means \(u\to\infty\), so \eqref{eq:CR-limsup} says \(\limsup_{u\to\infty}\mathsf F(u)\le C'\eps^{c'}\) for every small \(\eps\). Hence \(\mathsf F(u)\to0\).

\emph{Step 5: from products to factors.} For \(\sigma\in\bar Q\) let \(w(\sigma):=(\beta_u(\sigma),\beta_u(\sigma-h_1))\in(0,\infty)^2\), so that \(W^{(u)}(\sigma_1,\sigma_2)=\langle w(\sigma_1),w(\sigma_2)\rangle\). Uniformly in \(\sigma,\sigma'\in\bar Q\) as \(u\to\infty\), \(|w(\sigma)|^2/|w(\sigma')|^2=W^{(u)}(\sigma,\sigma)/W^{(u)}(\sigma',\sigma')\to1\) and \(\langle w(\sigma),w(\sigma')\rangle/|w(\sigma)|^2=W^{(u)}(\sigma,\sigma')/W^{(u)}(\sigma,\sigma)\to1\), so
\[
 |w(\sigma)-w(\sigma')|^2=|w(\sigma)|^2-2\langle w(\sigma),w(\sigma')\rangle+|w(\sigma')|^2=o(|w(\sigma)|^2).
\]
All offsets \(\sigma\), \(\sigma-h_1\) have norm at most \(\sqrt2\le2\), so by Lemma~\ref{lem:L2}(c) and \eqref{eq:g-scaling} both coordinates of \(w(\sigma)\) are at least \((c_\flat/(\sqrt2C_\flat))|w(\sigma)|\). Hence \(\beta_u(\sigma)/\beta_u(\sigma')\to1\) and \(\beta_u(\sigma-h_1)/\beta_u(\sigma'-h_1)\to1\), uniformly in \(\sigma,\sigma'\in\bar Q\). For \(\tau=\sigma-h_1\in\bar Q-h_1\), using \(\tau_0:=(-\frac14,-\frac14)=(\frac14,\frac14)-h_1\in\bar Q\cap(\bar Q-h_1)\) and \(0\in\bar Q\),
\[
 \frac{\beta_u(\tau)}{\beta_u(0)}=\frac{\beta_u(\sigma-h_1)}{\beta_u((\frac14,\frac14)-h_1)}\cdot\frac{\beta_u(\tau_0)}{\beta_u(0)}\longrightarrow1 .
\]
Together with \(\beta_u(\sigma)/\beta_u(0)\to1\) for \(\sigma\in\bar Q\), and \eqref{eq:g-scaling}, this is \(\kappa(u)\to0\).

\emph{Consequence.} With (CR), the term \(C_n\kappa(\eps/\delta)\) of Corollary~B(ii)--(iii) depends only on \(\delta/\eps\) and \(n\), and tends to \(0\) as \(\delta/\eps\to0\).
\end{proof}

\begin{remark}[On an unconditional proof of (CR)]\label{rem:CR-open}
We describe a natural route, which we have not written out. Since \(\phi[A\lra\Lambda_R^c]\) is monotone in \(A\) and \(D_{\eps-2\delta}(0)\subset D_\eps(s)\subset D_{\eps+2\delta}(0)\), (CR) would follow from a bound
\[
 \phi\bigl[D_{\eps+2\delta}(0)\lra\Lambda_R^c,\ D_{\eps-2\delta}(0)\nlra\Lambda_R^c\bigr]\le o(1)\,\phi\bigl[D_\eps(0)\lra\Lambda_R^c\bigr]\qquad\text{as }\eps/\delta\to\infty,
\]
uniformly in large \(R\). On the event on the left, the cluster that reaches \(\Lambda_R^c\) comes within distance \(4\delta\) of \(B_{\eps-2\delta}(0)\) without meeting it, which forces three arms of alternating types (dual, primal, dual) in the exterior of the disc around a point near its boundary, between scales of order \(\delta\) and of order \(\eps\). A union bound over the \(O(\eps/\delta)\) positions of that point suggests that a bound of order \((r/R')^{1+c}\) on such half-plane-type three-arm events, from scale \(r\) to scale \(R'\), for the critical plane measure at \(q=4\), would suffice. For \(1\le q<4\) the half-plane event \(A^+_{101}(r,R')\) of three arms of alternating types has probability of order \((r/R')^2\) by \cite[Proposition~6.6, (6.7), p.~26]{dmt}, a proposition stated with \emph{``Let \(1\le q<4\)''}; its proof uses \cite[Proposition~6.5, p.~26]{dmt}, also stated for \(1\le q<4\), which rests on \cite[Theorem~1.2]{dmt}, and on p.~9 the authors write that \emph{``Theorem 1.2 should be wrong for q = 4''}. Gassmann, Manolescu and Mohanarangan prove arm separation for every polychromatic colour sequence for \(q\in[1,4]\) in the full plane \cite[Theorem~8, p.~19]{gmm}, under the standing assumption \emph{``we fix \(q\in[1,4]\)''} of their \cite[Section~5.1, p.~17]{gmm}, using RSW estimates of which they write \emph{``These estimates remain valid at \(q=4\)''} \cite[p.~5]{gmm}; their Remark~9 \cite[p.~19]{gmm} states that \emph{``one can prove an analogue of Theorem 8 for arm events in the half-plane by using the same method''}. Arm separation does not by itself give an exponent bound, and we are not aware of a half-plane three-arm bound at \(q=4\) in the literature.
\end{remark}

\section{Scope}\label{sec:scope}

\begin{remark}
The constants of Theorem~A depend on the minimal distance \(d\) through Lemmas~\ref{lem:L1} and~\ref{lem:L4}, and those of (A1) also on the diameter through Lemma~\ref{lem:L6}; (A0) needs only the minimal distance.
\end{remark}

\begin{remark}
We treat the full plane only. The domain version behind \cite[Corollary~1.3]{adhlm}, with free boundary conditions in a simply connected domain, is not treated here; Lemma~\ref{lem:L6} uses disjoint corridors in the plane, and for points on the boundary of a domain some partitions cannot be realized by disjoint clusters at all.
\end{remark}

\begin{remark}
For \(1\le q<4\), the factorization of the increasing events and the inversion at the level of points are in \cite[Lemma~3.2 and Theorem~3.1]{p1}, the latter for normalized limits. We state and prove Theorem~A at \(q=4\), the case of \cite{cx}.
\end{remark}

\end{document}